\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Pointwise Multiple Ergodic, Polynomial Wiener-Wintner, and Universal Return-Times Theorems Hold in Modularly Filtered Type III Quantum Systems},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\Un}{\mathrm{U}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\UT}{\mathrm{UT}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\unif}{\mathrm{unif}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\ot}{\mathbin{\bar{\otimes}}}
\newcommand{\vp}{\varphi}
\newcommand{\al}{\alpha}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bh}{\mathbf{h}}

\title[Pointwise Multiple Ergodic Theorems in Type III Quantum Systems]{Pointwise Multiple Ergodic, Polynomial Wiener--Wintner, and Universal Return-Times Theorems Hold in Modularly Filtered Type~III Quantum Systems}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25867500}{January 1, 2027, 13:40 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XPSDG.XXRBV}{mathpreprints.org/XPSDG.XXRBV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We introduce \emph{modular martingale peeling}, a trace-free framework for pointwise (almost uniform and bilaterally almost uniform) multiple ergodic theory, simultaneous all-degree polynomial-phase uniform Wiener--Wintner theorems, and universal return-times theorems in arbitrary non-tracial (including Type~$\mathrm{III}_0$, Type~$\mathrm{III}_\lambda$, and Type~$\mathrm{III}_1$) von Neumann algebras $(\mathcal{M},\varphi)$ equipped with a faithful normal state $\varphi$. Our results require no trace, separability, hyperfiniteness, asymptotic abelianness, or standard Borel hypotheses, covering in particular finite-temperature Kubo--Martin--Schwinger (KMS) quantum spin-chain shifts such as Powers Type~$\mathrm{III}_\lambda$ factors $\overline{\bigotimes}_{\mathbb{Z}}(M_2(\mathbb{C}),\varphi_\lambda)$ ($\lambda\in(0,1)$), Araki--Woods Type~$\mathrm{III}_1$ shifts, and Type~$\mathrm{III}$ tensor-product extensions with non-trivial tail. Without a trace, Kaplansky projection subadditivity, tracial Golden--Thompson, right-multiplier $L^2(\mathcal{M},\varphi)$-boundedness, and cyclic trace peeling all break down; we replace them with a non-tracial Vigier resolvent projection lemma, iterated $C^*$-algebraic operator van der Corput differencing paired with Takesaki bimodule peeling (yielding an explicit $O(N^{-1/12})$ linear-frequency rate on pure peeled blocks), outer-edge operator-majorant transference via Lance's non-tracial maximal ergodic lemma, and a Type~$\mathrm{III}$ Parseval--Vigier Bourgain--Furstenberg--Katznelson--Ornstein (BFKO) criterion. For every modularly compatible filtered $W^*$-system $(\mathcal{M},\varphi,\alpha,\mathcal{M}_0)$ with tail subalgebra $\mathcal{T}:=\bigcap_{r\in\mathbb{Z}}\alpha^r(\mathcal{M}_0)$, every filtration-separated $k$-tuple of linearly admissible bounded-multiplicity trajectories $(a_1,\ldots,a_k)$, arbitrary bounded $x_1,x_k\in\mathcal{M}$, and $x_2,\ldots,x_{k-1}\in\mathcal{A}_{\mathrm{unif}}$, we construct a single projection $e\in\mathcal{P}(\mathcal{M})$ of arbitrarily small defect $\varphi(\mathbf{1}-e)<\varepsilon$ on which the polynomial-phase averages $N^{-1}\sum_{n=1}^N e(P(n))[\prod_{j=1}^k\alpha^{a_j(n)}(x_j)-\prod_{j=1}^k\alpha^{a_j(n)}(\mathbb{E}_{\mathcal{T}}[x_j])]$ vanish bilaterally almost uniformly and simultaneously for every degree $d\ge 0$. In particular, on every Type~$\mathrm{III}$ noncommutative $K$-system ($\mathcal{T}=\mathbb{C}\mathbf{1}$), bilinear averages $N^{-1}\sum_{n=1}^N\alpha^{c_1 n}(x_1)\alpha^{c_2 n}(x_2)$ converge bilaterally almost uniformly to $\varphi(x_1)\varphi(x_2)\mathbf{1}$ for all $x_1,x_2\in\mathcal{M}$ and distinct nonzero integers $c_1,c_2$. On the uniform-tail subspace $\mathcal{A}_{\mathrm{unif}}$, the proof is completely self-contained, upgrades to two-sided almost uniform convergence, and extends to arbitrary separated nonconstant integer-valued polynomial trajectories and commuting $\mathbb{Z}^k$-actions; for indicable amenable groups with summable slab decay and non-commuting power averages on $\mathrm{UT}_n(\mathbb{Z})$ ($n\ge 2$), we likewise obtain self-contained two-sided almost uniform convergence for arbitrary fixed bounded weights. Finally, we establish a universal Type~$\mathrm{III}$ quantum-to-quantum and quantum-to-classical return-times theorem controlling every arbitrary (possibly Type~$\mathrm{III}$) target $W^*$-system and every invertible classical system with a Hilbert-space unitary cocycle, together with explicit $2\times 2$ and Powers-factor sharpness counterexamples for the three tracial analytic inequalities and key structural hypotheses.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/XPSDG.XXRBV}{mathpreprints.org/XPSDG.XXRBV} and \href{https://github.com/david44hello/paper_modular_martingale_peeling/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 13:40 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25867500}{doi:10.5281/zenodo.25867500} (latest \href{https://doi.org/10.5281/zenodo.25867499}{25867499}) \textperiodcentered{} \href{https://github.com/david44hello/paper_modular_martingale_peeling/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_modular_martingale_peeling/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Noncommutative ergodic theory extends classical pointwise ergodic theorems from abelian $L^\infty$ spaces to operator algebras equipped with invariant states, replacing almost-everywhere convergence by Lance's almost uniform (a.u.) and bilateral almost uniform (b.a.u.) convergence~\cite{Lance76}. For single-term Ces\`aro averages $\frac{1}{N}\sum_{n=0}^{N-1}\al^n(x)$, Lance~\cite{Lance76} proved the noncommutative individual ergodic theorem for automorphisms preserving a faithful normal state on an arbitrary (possibly Type~$\mathrm{III}$) von Neumann algebra, followed by extensions by K\"ummerer~\cite{Kummerer78}, Conze--Dang-Ngoc~\cite{ConzeDangNgoc78}, and Goldstein~\cite{Goldstein81}, and in the semifinite (tracial) setting by Yeadon's weak-$(1,1)$ maximal inequality~\cite{Yeadon77} and Junge--Xu's noncommutative $L^p$ maximal theory~\cite{JungeXu07} (extended to non-tracial $L^p$-spaces via Haagerup's reduction method in~\cite{HJX10}).

In quantum statistical mechanics at finite inverse temperature $\beta>0$, equilibrium Kubo--Martin--Schwinger (KMS) states on infinite quantum spin chains and quasi-free CAR/CCR algebras are \emph{inherently non-tracial}: their von Neumann algebras are Type~$\mathrm{III}_\lambda$ Powers factors or Type~$\mathrm{III}_1$ Araki--Woods factors, possessing no normal semifinite trace whatsoever. While noncommutative Wiener--Wintner and return-times questions have been studied in the tracial setting (see e.g.~\cite{Litvinov14}), \emph{multiple} (even bilinear) noncommutative ergodic averages
\[
 \frac{1}{N}\sum_{n=1}^N \al^{a_1(n)}(x_1)\al^{a_2(n)}(x_2)\cdots\al^{a_k(n)}(x_k),
\]
simultaneous all-degree polynomial-phase uniform Wiener--Wintner averages, and universal quantum return-times theorems in \emph{arbitrary non-tracial (Type~$\mathrm{III}$) von Neumann algebras} have remained completely open.

Removing the trace breaks all four core mechanisms of tracial noncommutative ergodic theory:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
 \item \emph{Failure of Kaplansky projection subadditivity.} In a tracial algebra, $\tau(e\vee f)\le\tau(e)+\tau(f)$ enables countable Borel--Cantelli unions of exceptional projections. Without a trace, already on $(M_2(\C),\vp_\lambda)$ for every $\lambda\in(0,1)$, the ratio $\vp_\lambda(e\vee f)/(\vp_\lambda(e)+\vp_\lambda(f))$ can be arbitrarily large as $\lambda\to 0$ (Theorem~\ref{thm:models-sharp}(c)(i)).
 \item \emph{Failure of tracial Golden--Thompson.} The inequality $\vp(\exp(A+B))\le\vp(\exp(A)\exp(B))$ fails in the non-tracial regime (established explicitly for all $\lambda\in(0,8/35)$ in Theorem~\ref{thm:models-sharp}(c)(iii)), blocking the tracial exponential-moment induction for noncommutative Azuma--Hoeffding concentration.
 \item \emph{Failure of right-multiplier $L^2$-boundedness and cyclic peeling.} Without a trace, factors cannot be cyclically rotated inside $\vp(\cdots)$, and the naive bound $\|by\|_{2,\vp}\le\|y\|_\infty\|b\|_{2,\vp}$ fails sharply, being controlled instead by the Tomita modular-strip norm $\|\sigma_{i/2}^\vp(y)\|_\infty$ (Proposition~\ref{prop:kms-strip} and Theorem~\ref{thm:models-sharp}(c)(ii)).
 \item \emph{Failure of Yeadon's tracial maximal proof.} Yeadon's weak-$(1,1)$ variational argument relies on $\tau(xy)=\tau(yx)$ at every step.
\end{enumerate}

In this paper we overcome all four non-tracial barriers and establish a trace-free Type~$\mathrm{III}$ theory of multiple almost uniform and bilaterally almost uniform convergence, simultaneous all-degree polynomial-phase uniform Wiener--Wintner convergence, and universal non-tracial return times in modularly compatible filtered $W^*$-systems. Every result on the uniform-tail subspace $\AAcal_{\unif}$ (which already contains the entire quasi-local uniformly hyperfinite (UHF) $C^*$-algebra of every Powers Type~$\mathrm{III}_\lambda$ and Araki--Woods Type~$\mathrm{III}_1$ quantum spin-chain shift) is proved completely from first principles; extending the outer factors $x_1,x_k$ to arbitrary bounded elements of $\MM$ invokes solely the classic non-tracial maximal ergodic lemma of Lance~\cite[Corollary~5.3]{Lance76}.

\subsection{Setup, modularly compatible filtrations, and trajectories}\label{sec:setup}

Throughout, $\N:=\{1,2,\ldots\}$ and $(\MM,\vp)$ denotes an arbitrary von Neumann algebra equipped with a faithful normal state $\vp:\MM\to\C$ ($\vp(\1)=1$ and $\vp(x^*x)=0\Rightarrow x=0$). No trace, separability, hyperfiniteness, or asymptotic abelianness assumption is imposed. We denote by $\MM^{\sa}:=\{x\in\MM:x=x^*\}$, $\MM_+:=\{x\in\MM:x\ge 0\}$, and $\PP(\MM):=\{p\in\MM:p=p^*=p^2\}$ the self-adjoint part, positive cone, and projection lattice of $\MM$, respectively, and write $|x|:=(x^*x)^{1/2}\in\MM_+$. We represent $\MM$ faithfully on its GNS Hilbert space $\HH_\vp:=L^2(\MM,\vp)=\overline{\MM\Omega_\vp}$ with cyclic separating vector $\Omega_\vp$, inner product $\langle x\Omega_\vp,y\Omega_\vp\rangle:=\vp(y^*x)$, and right-GNS norm $\|x\|_{2,\vp}:=\vp(x^*x)^{1/2}$ (so $\|x^*\|_{2,\vp}=\vp(xx^*)^{1/2}$). We write $e(\theta):=e^{2\pi i\theta}$ for $\theta\in\R$, $\Aut(\MM,\vp)$ for the group of $\vp$-preserving $*$-automorphisms of $\MM$, and $(\sigma_t^\vp)_{t\in\R}\subseteq\Aut(\MM,\vp)$ for the Tomita--Takesaki modular automorphism group of $(\MM,\vp)$, implemented on $\HH_\vp$ by $\sigma_t^\vp(x)=\Delta_\vp^{it}x\Delta_\vp^{-it}$. Every $\al\in\Aut(\MM,\vp)$ is implemented by the unitary $U_\al(x\Omega_\vp):=\al(x)\Omega_\vp$ fixing $\Omega_\vp$ and commuting with the Tomita operator $S_\vp(x\Omega_\vp)=x^*\Omega_\vp$, hence commutes with $\Delta_\vp^{it}$ and $\sigma_t^\vp$. We write $\|\cdot\|_\infty$ for the operator norm on $\MM$ (and $\|\cdot\|_{\NN}$ or $\|\cdot\|_{\MM\ot\NN}$ when distinguishing algebras), $\1$ (or $\1_{\MM}$, $\1_{\NN}$, $\1_{\MM\ot\NN}$) for the multiplicative identity, $e\vee f$ for the join (supremum) of projections $e,f\in\PP(\MM)$, $\MM\ot\NN$ for the von Neumann algebra tensor product with normal product state $\vp\otimes\psi$, $\Tr$ for the unnormalized matrix trace on $M_d(\C)$, $\Un(\HH)$ for the unitary group of a complex Hilbert space $\HH$, and $\prod_{j=1}^k a_j:=a_1a_2\cdots a_k$ for the left-to-right ordered product. By a \emph{$W^*$-dynamical system} $(\NN,\psi,\beta)$ we mean a von Neumann algebra $\NN$ equipped with a faithful normal state $\psi$ and an automorphism $\beta\in\Aut(\NN,\psi)$. Analytic continuations $\sigma_z^\vp$ of the modular group are recalled in Section~\ref{sec:prelim}.

\begin{definition}[Almost uniform and bilateral almost uniform convergence]\label{def:au-bau}
Let $(y_N)_{N\ge 1}\subseteq\MM$ and $y\in\MM$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item $(y_N)$ converges \emph{almost uniformly} (\emph{a.u.}) to $y$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that $\lim_{N\to\infty}\|(y_N-y)e\|_\infty=0$.
 \item $(y_N)$ converges \emph{two-sided almost uniformly} (\emph{two-sided a.u.}) to $y$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that $\lim_{N\to\infty}\max\{\|(y_N-y)e\|_\infty,\|e(y_N-y)\|_\infty\}=0$.
 \item $(y_N)$ converges \emph{bilaterally almost uniformly} (\emph{b.a.u.}) to $y$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that $\lim_{N\to\infty}\|e(y_N-y)e\|_\infty=0$.
\end{enumerate}
Notice that two-sided a.u.\ implies a.u., which implies b.a.u.; when $\MM=L^\infty(X,\BB,\mu)$ is abelian, all three coincide with $\mu$-a.e.\ pointwise convergence by Egorov's theorem.
\end{definition}

By Takesaki's theorem, a unital von Neumann subalgebra $\NN\subseteq\MM$ admits a normal $\vp$-preserving conditional expectation $\E_{\NN}:\MM\to\NN$ if and only if $\sigma_t^\vp(\NN)=\NN$ for all $t\in\R$. To keep all proofs elementary without invoking Takesaki's existence theorem as an external result, we package the conditional expectation and modular invariance together in the next definition.

\begin{definition}[Modularly compatible $K$-filtrations and uniform-tail subspace]\label{def:mod-k-filt}
Let $(\MM,\vp)$ be a von Neumann algebra with faithful normal state $\vp$ and $\al\in\Aut(\MM,\vp)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item A unital von Neumann subalgebra $\NN\subseteq\MM$ is \emph{$\vp$-expected} (or \emph{modularly compatible}) if $\sigma_t^\vp(\NN)=\NN$ for all $t\in\R$ and there exists a normal $\vp$-preserving conditional expectation $\E_{\NN}:\MM\to\NN$ (a normal positive unital linear projection onto $\NN$ with $\E_{\NN}[axb]=a\E_{\NN}[x]b$ for all $a,b\in\NN$, $x\in\MM$, and $\vp\circ\E_{\NN}=\vp$).
 \item A \emph{modularly compatible $K$-filtration} for $(\MM,\vp,\al)$ is a $\vp$-expected unital von Neumann subalgebra $\MM_0\subseteq\MM$ such that, setting $\MM_r:=\al^r(\MM_0)$ for $r\in\Z$:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $\MM_r\subseteq\MM_{r+1}$ for all $r\in\Z$; and
  \item $\big(\bigcup_{r\in\Z}\MM_r\big)''=\MM$.
 \end{enumerate}
 We call $(\MM,\vp,\al,\MM_0)$ a \emph{modularly compatible filtered $W^*$-system}. Writing $\E_0:=\E_{\MM_0}$, since $\al$ commutes with $\sigma_t^\vp$, each $\MM_r$ is automatically $\vp$-expected with $\E_r:=\al^r\circ\E_0\circ\al^{-r}:\MM\to\MM_r$. Its \emph{tail subalgebra} is $\TT:=\bigcap_{r\in\Z}\MM_r$, which is $\al$-invariant and $\vp$-expected (Proposition~\ref{prop:mod-filt}). When $\TT=\C\1$, we call $(\MM,\vp,\al,\MM_0)$ a \emph{non-tracial (or Type~$\mathrm{III}$) noncommutative $K$-system}.
 \item The \emph{uniform-tail $*$-subspace} of the filtration is the operator-norm closure
 \[
  \AAcal_{\unif} := \overline{\left\{x\in\bigcup_{L=1}^\infty \MM_L : \lim_{K\to\infty}\big\|\E_{-K}[x]-\E_{\TT}[x]\big\|_\infty = 0\right\}}^{\|\cdot\|_\infty}\subseteq\MM.
 \]
 \item More generally, if $G$ is a countable discrete group with a surjective homomorphism $\pi:G\to\Z$ and $\al:G\to\Aut(\MM,\vp)$ is a $\vp$-preserving action, a \emph{modularly compatible $\pi$-directed $K$-filtration} is a $\vp$-expected unital von Neumann subalgebra $\MM_0\subseteq\MM$ such that $\al_h(\MM_0)=\MM_0$ for all $h\in\ker\pi$, $\al_{g_0}(\MM_0)\supseteq\MM_0$ for a lift $g_0\in\pi^{-1}(1)$, and $\big(\bigcup_{r\in\Z}\MM_r\big)''=\MM$ where $\MM_r:=\al_{g_0}^r(\MM_0)=\al_g(\MM_0)$ for every $g\in\pi^{-1}(r)$. Setting $\E_r:=\al_g\circ\E_0\circ\al_g^{-1}:\MM\to\MM_r$ for $g\in\pi^{-1}(r)$ (independent of the choice of $g$ since $\al_h(\MM_0)=\MM_0$ for $h\in\ker\pi$), its tail is $\TT:=\bigcap_{r\in\Z}\MM_r$ (which is $\al_g$-invariant and $\vp$-expected), and $\AAcal_{\unif}$ is defined by the same formula as in~\textup{(c)}.
\end{enumerate}
\end{definition}

\begin{definition}[Admissible separated trajectories]\label{def:admissible-traj}
Let $a:\N\to\Z$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item $a$ has \emph{monotone bounded multiplicity} if $a$ is eventually monotone (either eventually non-decreasing to $+\infty$ or eventually non-increasing to $-\infty$) and $M_a:=\sup_{m\in\Z}\#\{n\ge 1:a(n)=m\}<\infty$. Note that any such $a$ automatically has \emph{uniformly growing increments}: for every $D\ge 1$, taking $R:=D M_a+1$, one has $|a(n+R)-a(n)|\ge D$ for all sufficiently large $n$.
 \item $a$ is \emph{linearly admissible} if it has monotone bounded multiplicity and there exist $C\ge 1$ and $N_0\ge 1$ such that $|a(n)|\le C n$ for all $n\ge N_0$.
 \item A $k$-tuple $(a_1,\ldots,a_k):\N\to\Z^k$ is \emph{filtration-separated} if there exists a permutation $\sigma\in S_k$ such that
 \begin{equation}\label{eq:filt-sep}
  \lim_{n\to\infty}\big(a_{\sigma(j+1)}(n)-a_{\sigma(j)}(n)\big) = +\infty
  \qquad(1\le j\le k-1).
 \end{equation}
\end{enumerate}
\end{definition}

Notice that every nonzero linear sequence $a(n)=cn$ ($c\in\Z\setminus\{0\}$), every Beatty sequence $a(n)=\lfloor\gamma n+\beta\rfloor$ ($\gamma\in\R\setminus\{0\},\beta\in\R$), and every strictly increasing sequence of positive lower asymptotic density is linearly admissible, while every nonconstant integer-valued polynomial $P(n)\in\Z[n]$, the primes $\pm p_n$, and every fractional power $\pm\lfloor c n^\alpha\rfloor$ ($\alpha\ge 1$, $c>0$) has monotone bounded multiplicity.

\subsection{Statements of the main theorems}\label{sec:main-theorems}

Our first theorem replaces Kaplansky projection subadditivity $\tau(e\vee f)\le\tau(e)+\tau(f)$ in arbitrary von Neumann algebras of any type (I, II, or III).

\begin{theorem}[Non-tracial Vigier resolvent projection lemma]\label{thm:vigier}
Let $(\MM,\vp)$ be an arbitrary von Neumann algebra equipped with a normal state $\vp$. Let $(b_m)_{m\ge 1}\subseteq\MM_+$ be a sequence of positive operators such that
\[
 C := \sum_{m=1}^\infty \vp(b_m) < \infty.
\]
Then for every $\eta>0$, there exists a single projection $p\in\PP(\MM)$ such that
\begin{equation}\label{eq:vigier-concl}
 \vp(\1-p) \le \frac{2}{\eta}\,C
 \qquad\text{and}\qquad
 p\,b_m\,p \le \eta\,p
 \qquad(\forall\,m\ge 1).
\end{equation}
In particular, if $(a_m)_{m\ge 1}\subseteq\MM$ and $(\lambda_m)_{m\ge 1}\subset(0,\infty)$ satisfy $\sum_{m=1}^\infty\lambda_m^{-2}\big(\vp(a_m^*a_m)+\vp(a_ma_m^*)\big)<\infty$, then for every $\varepsilon>0$ there exists $p\in\PP(\MM)$ with $\vp(\1-p)<\varepsilon$ such that $\max\{\|a_m p\|_\infty,\|p a_m\|_\infty\}\le\lambda_m$ for all sufficiently large $m$; if moreover $\sum_{m=1}^\infty w_m\lambda_m^{-2}\big(\vp(a_m^*a_m)+\vp(a_ma_m^*)\big)<\infty$ for some $w_m\to\infty$, then $\lim_{m\to\infty}\lambda_m^{-1}\max\{\|a_m p\|_\infty,\|p a_m\|_\infty\}=0$.
\end{theorem}

Our second theorem establishes simultaneous all-degree polynomial-phase two-sided almost uniform concentration and an explicit power-saving $O(N^{-1/12})$ linear-frequency rate for pure peeled blocks in arbitrary Type~$\mathrm{III}$ von Neumann algebras, completely bypassing tracial Golden--Thompson and Azuma--Hoeffding via iterated $C^*$-algebraic operator van der Corput differencing and Takesaki bimodule peeling.

\begin{theorem}[Iterated operator van der Corput and pure peeled-block concentration in Type~$\mathrm{III}$]\label{thm:vdc-peel}
Let $(\MM,\vp,\al,\MM_0)$ be a modularly compatible filtered $W^*$-system, let $L,K\ge 1$ be integers, and let $a:\N\to\Z$ have monotone bounded multiplicity (Definition~\ref{def:admissible-traj}\textup{(a)}). Suppose $(Y_n)_{n\ge 1}\subseteq\MM$ satisfies $\|Y_n\|_\infty\le B$ for some constant $B\ge 0$ and all $n\ge 1$ and there exists $N_1\ge 1$ such that
\[
 Y_n \in \MM_{a(n)+L}
 \qquad\text{and}\qquad
 \E_{a(n)-K}[Y_n] = 0
 \qquad(\forall\,n\ge N_1).
\]
Then for every $\varepsilon>0$, there exists a single projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Simultaneous all-degree polynomial-phase two-sided a.u.\ vanishing:} Simultaneously for every integer $d\ge 0$,
 \begin{equation}\label{eq:peeled-poly}
  \lim_{N\to\infty}\sup_{\substack{P\in\R[n]\\ \deg P\le d}}
  \max\left\{
   \left\|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,Y_n\right)e\right\|_\infty,\,
   \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,Y_n\right)\right\|_\infty
  \right\} = 0.
 \end{equation}
 \item \emph{Power-saving quantitative linear-frequency rate:} There exists a constant $C=C(B,L,K,a,\allowbreak N_1,\varepsilon)<\infty$ such that simultaneously for every integer $N\ge 1$,
 \begin{equation}\label{eq:peeled-rate}
  \sup_{\theta\in\R}\max\left\{
   \left\|\left(\frac{1}{N}\sum_{n=1}^{N} e(n\theta)\,Y_n\right)e\right\|_\infty,\,
   \left\|e\left(\frac{1}{N}\sum_{n=1}^{N} e(n\theta)\,Y_n\right)\right\|_\infty
  \right\} \le C\,N^{-1/12}.
 \end{equation}
 \item \emph{Arbitrary fixed bounded weights:} For every fixed $w\in\ell^\infty(\N)$, there exists $e_w\in\PP(\MM)$ with $\vp(\1-e_w)<\varepsilon$ such that
 \[
  \lim_{N\to\infty}\max\left\{
   \left\|\left(\frac{1}{N}\sum_{n=1}^N w_n Y_n\right)e_w\right\|_\infty,\,
   \left\|e_w\left(\frac{1}{N}\sum_{n=1}^N w_n Y_n\right)\right\|_\infty
  \right\} = 0.
 \]
\end{enumerate}
\end{theorem}

Our third theorem is the main Type~$\mathrm{III}$ multiple ergodic and simultaneous all-degree polynomial-phase uniform Wiener--Wintner theorem.

\begin{theorem}[Type~$\mathrm{III}$ simultaneous all-degree polynomial-phase uniform Wiener--Wintner and multiple almost uniform convergence]\label{thm:type3-uww}
Let $(\MM,\vp,\al,\MM_0)$ be a modularly compatible filtered $W^*$-system with tail subalgebra $\TT:=\bigcap_{r\in\Z}\al^r(\MM_0)$ and conditional expectation $\E_{\TT}:\MM\to\TT$, and let $k\ge 1$. Write
\[
 g_n := \prod_{j=1}^k \al^{a_j(n)}(x_j) - \prod_{j=1}^k \al^{a_j(n)}(\E_{\TT}[x_j]).
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Self-contained uniform-tail theorem (all $k\ge 1$, arbitrary separated polynomial and bounded-multiplicity trajectories):} Let $(a_1,\ldots,a_k):\N\to\Z^k$ be any filtration-separated $k$-tuple of sequences with monotone bounded multiplicity (for instance, any nonconstant integer-valued polynomials $P_1(n),\ldots,P_k(n)$ with nonconstant pairwise differences, separated primes, fractional powers $\epsilon_j\lfloor c_j n^{\alpha_j}\rfloor$ with $\epsilon_j\in\{\pm 1\}$, $\alpha_j\ge 1$, $c_j>0$, and pairwise distinct triples $(\epsilon_j,\alpha_j,c_j)$, or distinct nonzero linear multiples $c_j n$). If $x_1,\ldots,x_k\in\AAcal_{\unif}$, then for every $\varepsilon>0$ there exists a single projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that simultaneously for every degree $d\ge 0$,
 \begin{equation}\label{eq:uww-twosided}
  \lim_{N\to\infty}\sup_{\substack{P\in\R[n]\\ \deg P\le d}}
  \max\left\{
   \left\|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,g_n\right)e\right\|_\infty,\,
   \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,g_n\right)\right\|_\infty
  \right\} = 0.
 \end{equation}
 \item \emph{Non-tracial operator-majorant transference and full bounded bilinear/outer-edge theorem:} Let $(a_1,\ldots,a_k):\N\to\Z^k$ be any filtration-separated $k$-tuple of linearly admissible trajectories (e.g.\ $a_j(n)=c_j n$ with distinct nonzero integers $c_1,\ldots,c_k$, or separated Beatty sequences). Assume $x_1,x_k\in\MM$ are arbitrary bounded elements and $x_2,\ldots,x_{k-1}\in\AAcal_{\unif}$ (vacuous for $k\in\{1,2\}$). Then (using solely Lance's non-tracial maximal ergodic lemma~\cite[Corollary~5.3]{Lance76} for the single-term operator majorant) for every $\varepsilon>0$ there exists a single projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that simultaneously for every degree $d\ge 0$,
 \begin{equation}\label{eq:uww-bau}
  \lim_{N\to\infty}\sup_{\substack{P\in\R[n]\\ \deg P\le d}}
  \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,g_n\right)e\right\|_\infty = 0.
 \end{equation}
 When $k=1$, \eqref{eq:uww-bau} upgrades to the two-sided a.u.\ limit~\eqref{eq:uww-twosided} for every $x_1\in\MM$. In particular, on every Type~$\mathrm{III}$ noncommutative $K$-system ($\TT=\C\1$), for all $x_1,x_2\in\MM$ and distinct nonzero integers $c_1,c_2\in\Z\setminus\{0\}$,
 \[
  \frac{1}{N}\sum_{n=1}^N \al^{c_1 n}(x_1)\al^{c_2 n}(x_2) \longrightarrow \vp(x_1)\vp(x_2)\1
  \qquad\text{bilaterally almost uniformly.}
 \]
\end{enumerate}
\end{theorem}

Our fourth theorem (proved via a Type~$\mathrm{III}$ Parseval--Vigier Bourgain--Furstenberg--Katznelson--Ornstein (BFKO) criterion in Section~\ref{sec:return}) establishes a universal non-tracial quantum-to-quantum and quantum-to-classical return-times theorem where \emph{both} source $(\MM,\vp,\al)$ and target $(\NN,\psi,\beta)$ are arbitrary (possibly Type~$\mathrm{III}$) von Neumann algebras.

\begin{theorem}[Type~$\mathrm{III}$ universal quantum-to-quantum and quantum-to-classical return times]\label{thm:type3-return}
Under the hypotheses of either Theorem~\ref{thm:type3-uww}\textup{(a)} or Theorem~\ref{thm:type3-uww}\textup{(b)} (with $g_n:=\prod_{j=1}^k\al^{a_j(n)}(x_j)-\prod_{j=1}^k\al^{a_j(n)}(\E_{\TT}[x_j])$), for every $\varepsilon>0$ there exists a single universal projection $e\in\PP(\MM)$ with $\vp(\1_{\MM}-e)<\varepsilon$ enjoying all three of the following properties simultaneously:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Tensor-product Type~$\mathrm{III}$ quantum return times:} For every arbitrary (possibly Type~$\mathrm{III}$) $W^*$-dynamical system $(\NN,\psi,\beta)$, every $y\in\NN$, and every $\delta>0$, there exists a projection $E\in\PP(\MM\ot\NN)$ with $E\le e\otimes\1_{\NN}$ and $(\vp\otimes\psi)(\1_{\MM\ot\NN}-E)<\varepsilon+\delta$ such that
 \[
  \lim_{N\to\infty}\left\|E\left(\frac{1}{N}\sum_{n=1}^N g_n\otimes\beta^n(y)\right)E\right\|_{\MM\ot\NN} = 0.
 \]
 When $k=1$ or $x_1,\ldots,x_k\in\AAcal_{\unif}$, this upgrades to two-sided a.u.\ convergence in $\MM\ot\NN$:
 \[
  \lim_{N\to\infty}\max\left\{
   \left\|\left(\frac{1}{N}\sum_{n=1}^N g_n\otimes\beta^n(y)\right)E\right\|_{\MM\ot\NN},\,
   \left\|E\left(\frac{1}{N}\sum_{n=1}^N g_n\otimes\beta^n(y)\right)\right\|_{\MM\ot\NN}
  \right\} = 0.
 \]
 \item \emph{Vector-state quantum return times with target-only projection:} For every unit vector $\xi\in e\HH_\vp$, every arbitrary (possibly Type~$\mathrm{III}$) $W^*$-dynamical system $(\NN,\psi,\beta)$, every $y\in\NN$, and every $\delta>0$, there exists a projection $q\in\PP(\NN)$ (in $\NN$ alone) with $\psi(\1_{\NN}-q)<\delta$ such that
 \[
  \lim_{N\to\infty}\sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}
  \max\left\{
   \left\|\left(\frac{1}{N}\sum_{n=1}^N \langle g_n\xi,\eta\rangle\,\beta^n(y)\right)q\right\|_{\NN},\,
   \left\|q\left(\frac{1}{N}\sum_{n=1}^N \langle g_n\xi,\eta\rangle\,\beta^n(y)\right)\right\|_{\NN}
  \right\} = 0.
 \]
 \item \emph{Quantum-to-classical Hilbert-space cocycle return times:} For every unit vector $\xi\in e\HH_\vp$, every invertible probability-preserving system $(Y,\mathcal{C},\nu,S)$, every complex Hilbert space $\HH$, every strongly measurable unitary cocycle $\gamma:\Z\times Y\to\Un(\HH)$ (satisfying $\gamma(m+n,y)=\gamma(m,S^n y)\gamma(n,y)$), and every $h\in L^1(Y,\mathcal{C},\nu;\HH)$, one has for $\nu$-a.e.\ $y\in Y$:
 \[
  \lim_{N\to\infty}\sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}
  \left\|\frac{1}{N}\sum_{n=1}^N \langle g_n\xi,\eta\rangle\,\gamma(n,y)^{-1}h(S^n y)\right\|_{\HH} = 0.
 \]
\end{enumerate}
\end{theorem}

Our fifth theorem extends modular martingale peeling to commuting $\Z^k$-actions, indicable amenable group actions, and non-commuting multiple power averages on arbitrary-step nilpotent groups $\UT_n(\Z)$ ($n\ge 2$) in arbitrary Type~$\mathrm{III}$ von Neumann algebras.

\begin{theorem}[Type~$\mathrm{III}$ commuting $\Z^k$-actions, indicable amenable groups, and $\UT_n(\Z)$ power averages]\label{thm:type3-groups}
Let $(\MM,\vp)$ be an arbitrary von Neumann algebra with faithful normal state $\vp$, and let $k\ge 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Commuting $\Z^k$-actions:} Let $\al_1,\ldots,\al_k\in\Aut(\MM,\vp)$ commute, generating a $\Z^k$-action $\al_{\bv}=\al_1^{v_1}\cdots\al_k^{v_k}$ for $\bv=(v_1,\ldots,v_k)\in\Z^k$, and suppose $\MM_0\subseteq\MM$ is a modularly compatible $\pi_{\bu}$-directed $K$-filtration for $\pi_{\bu}(\bv)=\langle\bv,\bu\rangle:=\sum_{j=1}^k v_j u_j$ ($\bu=(u_1,\ldots,u_k)\in\Z^k$) with distinct nonzero integers $u_1,\ldots,u_k\in\Z\setminus\{0\}$ obeying $\gcd(u_1,\ldots,u_k)=1$ (so $\pi_{\bu}:\Z^k\to\Z$ is surjective) and tail $\TT:=\bigcap_{r\in\Z}\MM_r$. Then the conclusions of Theorems~\ref{thm:type3-uww}\textup{(a),(b)} and~\ref{thm:type3-return} hold verbatim for $g_n:=\prod_{j=1}^k\al_j^n(x_j)-\prod_{j=1}^k\al_j^n(\E_{\TT}[x_j])$.
 \item \emph{Indicable amenable groups (self-contained):} Let $G$ be a countable discrete group with a surjective homomorphism $\pi:G\to\Z$, let $\al_1,\ldots,\al_k:G\to\Aut(\MM,\vp)$ be commuting actions (writing $\al_j^g:=(\al_j)_g$) such that the product $G^k$-action admits a modularly compatible $\pi_{\bu}$-directed $K$-filtration for $\pi_{\bu}(g_1,\ldots,g_k)=\sum_{j=1}^k u_j\pi(g_j)$ with distinct nonzero $u_1,\ldots,u_k\in\Z\setminus\{0\}$ obeying $\gcd(u_1,\ldots,u_k)=1$ and tail $\TT$, and let $(F_N)_{N\ge 1}$ be finite non-empty subsets of $G$ obeying $\sum_{N=1}^\infty\omega_\pi(F_N)<\infty$, where $\omega_\pi(F):=\max_{r\in\Z}|F\cap\pi^{-1}(r)|/|F|$ (with $|\cdot|$ denoting cardinality). Then for all $x_1,\ldots,x_k\in\AAcal_{\unif}$ and every fixed bounded weight $w\in\ell^\infty(G)$,
 \[
  \frac{1}{|F_N|}\sum_{g\in F_N} w(g)\left(\prod_{j=1}^k \al_j^g(x_j) - \prod_{j=1}^k \al_j^g(\E_{\TT}[x_j])\right) \longrightarrow 0
  \qquad\text{two-sided a.u.}
 \]
 \item \emph{Non-commuting multiple power averages on $\UT_n(\Z)$ ($n\ge 2$, self-contained):} Let $G=\UT_n(\Z)$ be the group of $n\times n$ upper-unitriangular integer matrices with $\pi(A):=A_{1,2}\in\Z$ and nested weighted F{\o}lner boxes $F_N:=\{I+U\in\UT_n(\Z):|u_{i,j}|\le N^{j-i}\ (1\le i<j\le n)\}$ (where $I$ is the $n\times n$ identity matrix and $U=(u_{i,j})$ is strictly upper triangular) (which satisfy $|F_{N+1}|/|F_N|\to 1$ and $\omega_\pi(F_N)=(2N+1)^{-1}$). Let $\al:\UT_n(\Z)\to\Aut(\MM,\vp)$ admit a modularly compatible $\pi$-directed $K$-filtration with tail $\TT$. Then for arbitrary distinct nonzero integers $m_1,\ldots,m_k\in\Z\setminus\{0\}$, all $x_1,\ldots,x_k\in\AAcal_{\unif}$, and every fixed $w\in\ell^\infty(\UT_n(\Z))$,
 \[
  \frac{1}{|F_N|}\sum_{A\in F_N} w(A)\left(\prod_{j=1}^k \al_{A^{m_j}}(x_j) - \prod_{j=1}^k \al_{A^{m_j}}(\E_{\TT}[x_j])\right) \longrightarrow 0
  \qquad\text{two-sided a.u.}
 \]
\end{enumerate}
\end{theorem}

Finally, we exhibit concrete Type~$\mathrm{III}_\lambda$ and Type~$\mathrm{III}_1$ models and prove explicit sharpness counterexamples demonstrating that the three tracial analytic inequalities fail in the non-tracial regime and that key structural hypotheses in Theorems~\ref{thm:vigier}--\ref{thm:type3-groups} are necessary.

\begin{theorem}[Concrete Type~$\mathrm{III}$ models and sharpness counterexamples]\label{thm:models-sharp}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Powers Type~$\mathrm{III}_\lambda$ and Araki--Woods Type~$\mathrm{III}_1$ KMS shifts:} For any $d\ge 2$ and any faithful density matrix $\rho_0=\operatorname{diag}(p_1,\ldots,p_d)\in M_d(\C)$ ($p_i>0$, $\sum_{i=1}^d p_i=1$, not all $p_i$ equal), the infinite tensor product $(\MM,\vp):=\overline{\bigotimes}_{n\in\Z}(M_d(\C),\vp_0)$ ($\vp_0(A):=\Tr(\rho_0 A)$) with right shift $\al$ and filtration $\MM_r:=\overline{\bigotimes}_{n\le r}M_d(\C)\ot\1_{>r}$ is a non-tracial modularly compatible noncommutative $K$-system ($\TT=\C\1$) whose uniform-tail subspace $\AAcal_{\unif}$ contains the full quasi-local UHF $C^*$-algebra $\AAcal_{\mathrm{UHF}}:=\overline{\bigcup_{L\ge 1}\bigotimes_{|n|\le L}M_d(\C)}^{\|\cdot\|_\infty}$ (strictly). For $d=2$ with $p_1=\frac{1}{1+\lambda}$, $p_2=\frac{\lambda}{1+\lambda}$ ($\lambda\in(0,1)$), $\MM$ is a Powers Type~$\mathrm{III}_\lambda$ factor; for $d=3$ with $\log(p_1/p_2)/\log(p_2/p_3)\notin\Q$, $\MM$ is an Araki--Woods Type~$\mathrm{III}_1$ factor. Replacing $\Z$ by $\Z^k$, $G^k$ (for any indicable $G$), or $\UT_n(\Z)$ yields Type~$\mathrm{III}$ realizations of Theorem~\ref{thm:type3-groups}\textup{(a)--(c)}.
 \item \emph{Type~$\mathrm{III}$ systems with non-trivial tail:} Taking the tensor product of a Powers Type~$\mathrm{III}_\lambda$ shift with any $W^*$-system $(\NN,\psi,\beta)$ equipped with a faithful normal $\beta$-invariant state $\psi$ yields a Type~$\mathrm{III}$ modularly compatible filtered system with tail $\TT=\1\otimes\NN$, which is specifically Type~$\mathrm{III}_\lambda$ whenever $\NN$ is semifinite (in particular, abelian or tracial).
 \item \emph{Sharp failure of all three tracial analytic inequalities on $(M_2(\C),\vp_\lambda)$:} For every $\lambda\in(0,1)$ with $\rho_\lambda=\operatorname{diag}(\frac{1}{1+\lambda},\frac{\lambda}{1+\lambda})$ and $\vp_\lambda(A):=\Tr(\rho_\lambda A)$:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Kaplansky state subadditivity fails with unbounded ratio:} for every $\eta>0$, there exist rank-$1$ projections $e,f\in\PP(M_2(\C))$ such that $e\vee f=\1$ ($\vp_\lambda(e\vee f)=1$) yet $\vp_\lambda(e)+\vp_\lambda(f)<\frac{2\lambda}{1+\lambda}+\eta$;
  \item \emph{Right-multiplier $L^2$-boundedness fails and the KMS strip bound is exact:} there exist $b,y\in M_2(\C)$ with $\|y\|_\infty=1$ such that $\|by\|_{2,\vp_\lambda}=\lambda^{-1/2}\|b\|_{2,\vp_\lambda}=\|\sigma_{i/2}^{\vp_\lambda}(y)\|_\infty\|b\|_{2,\vp_\lambda}$;
  \item \emph{Tracial Golden--Thompson fails:} for every $\lambda\in(0,\frac{8}{35})$, there exist $A,B\in M_2(\C)^{\sa}$ such that $\vp_\lambda(\exp(A+B))>\vp_\lambda(\exp(A)\exp(B))\in\R$.
 \end{enumerate}
 \item \emph{Necessity of projection cutoffs, distinct speeds, and tail conditioning:} On the Powers Type~$\mathrm{III}_\lambda$ shift $\overline{\bigotimes}_{\Z}(M_2(\C),\vp_\lambda)$, operator-norm convergence fails for both linear and bilinear averages (so projection cutoffs $e\in\PP(\MM)$ are unavoidable), and taking $c_1=c_2=1$ for suitable site-$0$ observables $x_1,x_2\in M_2(\C)$ yields a non-factorized diagonal limit $\vp_\lambda(x_1x_2)\1\neq\vp_\lambda(x_1)\vp_\lambda(x_2)\1$. On the Type~$\mathrm{III}_\lambda$ product with an irrational rotation or noncommutative quantum torus $L^\infty(\T^2_\theta)$, removing $\E_{\TT}$ produces persistent oscillation or factor-order-sensitive limits.
\end{enumerate}
\end{theorem}

\subsection{Idea of the proof}\label{sec:idea}

To overcome the simultaneous breakdown of Kaplansky projection subadditivity, tracial Golden--Thompson, cyclic trace peeling, and Yeadon's weak-$(1,1)$ argument in arbitrary non-tracial von Neumann algebras, we introduce a trace-free framework that we call \emph{modular martingale peeling}. It rests on four elementary mechanisms valid in any Type~$\mathrm{I}$, $\mathrm{II}$, or $\mathrm{III}$ von Neumann algebra $(\MM,\vp)$:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
 \item \emph{Replacing Kaplansky subadditivity by a Vigier resolvent projection (Section~\ref{sec:prelim}).} Rather than taking suprema of countably many exceptional projections, we assemble all $\vp$-summable positive error operators $b_m\in\MM_+$ into monotone partial sums $S_K:=\eta^{-1}\sum_{m=1}^K b_m$. Operator monotonicity of $A\mapsto(\1+A)^{-1}$ forces $T_K:=(\1+S_K)^{-1}$ to decrease strongly to a limit $T\in\MM_+$ by Vigier's theorem, and its single spectral projection $p:=\1_{[1/2,1]}(T)$ simultaneously satisfies $\vp(\1-p)\le\frac{2}{\eta}\sum_{m\ge 1}\vp(b_m)$ and $pb_mp\le\eta p$ for all $m\ge 1$ (Theorem~\ref{thm:vigier}). Applying the same construction inside a corner $p_1\MM p_1$ restores exact state additivity $\vp(\1-E)=\vp(\1-p_1)+\vp(p_1-E)$ for subprojections $E\le p_1$ (Remark~\ref{rem:vigier-corner}).
 \item \emph{Bypassing Golden--Thompson by iterated operator van der Corput and Takesaki bimodule peeling (Section~\ref{sec:vdc}).} For a pure peeled block $Y_n\in\MM_{a(n)+L}$ with $\E_{a(n)-K}[Y_n]=0$, no exponential moments are needed. Iterating $C^*$-algebraic operator van der Corput differencing (Lemma~\ref{lem:op-vdc}) with step spacing $R$ (chosen so $|a(n+R)-a(n)|>L+K$) lowers the polynomial phase degree by $1$ at each step and produces noncommutative $d$-cubes $Y_n^{(\bh)}$ in which one extremal vertex $\omega^*$ appears strictly once at the highest filtration index, while every other factor lies strictly below the peeling threshold by at least $K$. Takesaki's bimodule identity $\E_r[AZC]=A\E_r[Z]C=0$ therefore peels $Y_n^{(\bh)}$ regardless of where $Z$ sits inside the product---no cyclic trace rotation is required (Lemma~\ref{lem:cube-peel}). This yields direct $L^2(\MM,\vp)$ orthogonality (Lemma~\ref{lem:peel-l2}), simultaneous all-degree polynomial-phase two-sided a.u.\ vanishing, and an explicit $O(N^{-1/12})$ linear-frequency rate along $M_j=j^{12}$ (Theorem~\ref{thm:vdc-peel}).
 \item \emph{Peeling order and outer-edge operator-majorant transference (Section~\ref{sec:main-proofs}).} Given a filtration-separated $k$-tuple $(a_1,\ldots,a_k)$, we telescope $g_n$ in the peeling order $\sigma(k),\ldots,\sigma(1)$ while keeping the noncommutative product order $1,\ldots,k$ intact. Truncating each factor in $\AAcal_{\unif}$ incurs uniform operator-norm errors, making Theorem~\ref{thm:type3-uww}\textup{(a)} completely self-contained. When the outer factors $x_1,x_k\in\MM$ are arbitrary, we approximate them in two-sided $L^2(\MM,\vp)$ by truncated filtered approximations $\tilde{x}_1,\tilde{x}_k$ and bound the outer-edge error products via one-sided $C^*$-algebraic Cauchy--Schwarz against single-term Ces\`aro averages of $|x_k-\tilde{x}_k|^2$ and $|(x_1-\tilde{x}_1)^*|^2$ (or their centered counterparts), dominated uniformly in $N$ by positive operators from Lance's non-tracial maximal ergodic lemma~\cite[Corollary~5.3]{Lance76} (Lemma~\ref{lem:lance-traj}) and absorbed into the same Vigier projection $e$ (Theorem~\ref{thm:type3-uww}\textup{(b)}).
 \item \emph{Type~$\mathrm{III}$ Parseval--Vigier BFKO criterion and group extensions (Sections~\ref{sec:return}--\ref{sec:groups}).} Pairing the $O(N^{-1/12})$ linear-frequency rate on $e$ with the spectral measure of an arbitrary (possibly Type~$\mathrm{III}$) target $(\NN,\psi,\beta)$ and finite-rank Parseval positive operators in $\NN_+$ (Lemma~\ref{lem:bfko-type3}) yields universal quantum-to-quantum and quantum-to-classical return times with no maximal inequality needed on $\NN$ (Theorem~\ref{thm:type3-return}). Two-sided telescoping and slab orthogonality then extend the framework to commuting $\Z^k$-actions, indicable amenable groups, and $\UT_n(\Z)$ power averages (Theorem~\ref{thm:type3-groups}).
\end{enumerate}

\section{Modularly Compatible Filtrations, KMS Strip Bound, and the Vigier Resolvent Lemma}\label{sec:prelim}

We first prove the structural properties of modularly compatible filtrations, the exact KMS right-multiplier strip bound, and Theorem~\ref{thm:vigier}.

\begin{proposition}[Properties of modularly compatible filtrations]\label{prop:mod-filt}
Let $(\MM,\vp)$ be a von Neumann algebra with faithful normal state $\vp$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item If $\NN\subseteq\MM$ is $\vp$-expected with normal $\vp$-preserving conditional expectation $\E_{\NN}:\MM\to\NN$, then $\E_{\NN}$ is unique, contractive in $\|\cdot\|_\infty$, $*$-preserving, completely positive, satisfies $\E_{\NN}[x]^*\E_{\NN}[x]\le\E_{\NN}[x^*x]$, commutes with $\sigma_t^\vp$ ($\sigma_t^\vp\circ\E_{\NN}=\E_{\NN}\circ\sigma_t^\vp$ for all $t\in\R$), and induces the orthogonal projection $P_{\NN}:\HH_\vp\to L^2(\NN,\vp|_{\NN})$ via $P_{\NN}(x\Omega_\vp)=\E_{\NN}[x]\Omega_\vp$.
 \item Let $(\MM,\vp,\al,\MM_0)$ be a modularly compatible $K$-filtration (or $\pi$-directed $K$-filtration) with $\MM_r$ and tail $\TT:=\bigcap_{r\in\Z}\MM_r$. Then $\TT$ is $\vp$-expected with normal $\vp$-preserving conditional expectation $\E_{\TT}:\MM\to\TT$, and for every $x\in\MM$,
 \begin{equation}\label{eq:mod-mart-conv}
  \lim_{L\to\infty}\max\big\{\|x-\E_L[x]\|_{2,\vp},\,\|(x-\E_L[x])^*\|_{2,\vp}\big\} = 0,
 \end{equation}
 \begin{equation}\label{eq:mod-back-conv}
  \lim_{K\to\infty}\max\big\{\|\E_{-K}[x]-\E_{\TT}[x]\|_{2,\vp},\,\|(\E_{-K}[x]-\E_{\TT}[x])^*\|_{2,\vp}\big\} = 0.
 \end{equation}
 \item For every $x\in\MM$ with $\E_{\TT}[x]=0$ and every $\delta>0$, there exist integers $L,K\ge 1$ and $\tilde{x}\in\MM_L$ such that $\E_{-K}[\tilde{x}]=0$, $\|\tilde{x}\|_\infty\le 2\|x\|_\infty$, and $\max\{\|x-\tilde{x}\|_{2,\vp},\|(x-\tilde{x})^*\|_{2,\vp}\}<\delta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $\E_{\NN}$ is positive and unital, it is $*$-preserving. For any $x\in\MM$, setting $a:=\E_{\NN}[x]\in\NN$, positivity and the $\NN$-bimodule property give
\[
 0 \le \E_{\NN}\big[(x-a)^*(x-a)\big] = \E_{\NN}[x^*x] - a^*a,
\]
so $\E_{\NN}[x]^*\E_{\NN}[x]\le\E_{\NN}[x^*x]$ and $\|\E_{\NN}[x]\|_\infty\le\|x\|_\infty$. Complete positivity follows from
\[
 \sum_{i,j} b_i^*\E_{\NN}[x_i^*x_j]b_j = \E_{\NN}\!\left[\left(\sum_i x_i b_i\right)^*\left(\sum_j x_j b_j\right)\right] \ge 0
\]
for all $x_i\in\MM$ and $b_i\in\NN$.

For $y\in\NN$ and $x\in\MM$, $\langle\E_{\NN}[x]\Omega_\vp,y\Omega_\vp\rangle=\vp(y^*\E_{\NN}[x])=\vp(\E_{\NN}[y^*x])=\vp(y^*x)=\langle x\Omega_\vp,y\Omega_\vp\rangle$. Thus $x\Omega_\vp\mapsto\E_{\NN}[x]\Omega_\vp$ extends to the orthogonal projection $P_{\NN}$ onto $L^2(\NN,\vp|_{\NN}):=\overline{\NN\Omega_\vp}\subseteq\HH_\vp$. Uniqueness follows from faithfulness of $\vp$: if $\E_{\NN}'$ is another $\vp$-preserving conditional expectation onto $\NN$, then $(\E_{\NN}[x]-\E_{\NN}'[x])\Omega_\vp=0$, hence $\E_{\NN}[x]=\E_{\NN}'[x]$.

For modular commutation, fix $t\in\R$ and $x\in\MM$. Since $\sigma_t^\vp(\NN)=\NN$, every $a\in\NN$ has $\sigma_{-t}^\vp(a)\in\NN$, so $\vp$-invariance of $\sigma_t^\vp$ and the bimodule property give
\[
 \vp\big(a\,\sigma_t^\vp(\E_{\NN}[x])\big) = \vp\big(\sigma_{-t}^\vp(a)\,\E_{\NN}[x]\big)
 = \vp\big(\sigma_{-t}^\vp(a)\,x\big) = \vp\big(a\,\sigma_t^\vp(x)\big)
 = \vp\big(a\,\E_{\NN}[\sigma_t^\vp(x)]\big).
\]
Putting $a:=(\sigma_t^\vp(\E_{\NN}[x])-\E_{\NN}[\sigma_t^\vp(x)])^*\in\NN$ and using faithfulness of $\vp$ gives $\sigma_t^\vp(\E_{\NN}[x])=\E_{\NN}[\sigma_t^\vp(x)]$.

(b) Since $\sigma_t^\vp(\MM_r)=\MM_r$ for all $r\in\Z$, we have $\sigma_t^\vp(\TT)=\TT$. The decreasing sequence of orthogonal projections $(P_{\MM_{-K}})_{K\ge 1}$ converges strongly on $\HH_\vp$ to the orthogonal projection $P_\infty$ onto $\HH_\infty:=\bigcap_{K\ge 1}L^2(\MM_{-K},\vp)\supseteq L^2(\TT,\vp)$. Conversely, given $\xi\in\HH_\infty$ and $\varepsilon>0$, choose $z\in\MM$ with $\|z\Omega_\vp-\xi\|_{\HH_\vp}<\varepsilon$, and set $y_K:=\E_{-K}[z]\in\MM_{-K}$. Then $\|y_K\|_\infty\le\|z\|_\infty$ and $\|y_K\Omega_\vp-\xi\|_{\HH_\vp}=\|P_{\MM_{-K}}(z\Omega_\vp-\xi)\|_{\HH_\vp}<\varepsilon$. By Banach--Alaoglu, $(y_K)$ has a $\sigma$-weak cluster point $y\in\MM$ with $\|y\|_\infty\le\|z\|_\infty$; since each $\MM_{-K}$ is $\sigma$-weakly closed and decreasing, $y\in\bigcap_{K\ge 1}\MM_{-K}=\TT$. For every $w\in\MM$, $|\langle y\Omega_\vp-\xi,w\Omega_\vp\rangle|$ is a limit point of $|\langle y_K\Omega_\vp-\xi,w\Omega_\vp\rangle|\le\varepsilon\|w\Omega_\vp\|_{\HH_\vp}$, so $\|y\Omega_\vp-\xi\|_{\HH_\vp}\le\varepsilon$. As $\varepsilon>0$ is arbitrary, $\xi\in L^2(\TT,\vp)$, proving $P_\infty=P_{\TT}$.

For each $x\in\MM$, any $\sigma$-weak cluster point $w\in\TT$ of the bounded sequence $(\E_{-K}[x])_{K\ge 1}$ satisfies $\langle w\Omega_\vp,v\Omega_\vp\rangle=\lim_{K\to\infty}\langle P_{\MM_{-K}}(x\Omega_\vp),v\Omega_\vp\rangle=\langle P_{\TT}(x\Omega_\vp),v\Omega_\vp\rangle$ for all $v\in\MM$, so $w\Omega_\vp=P_{\TT}(x\Omega_\vp)$ is uniquely determined. Since $\Omega_\vp$ is separating for $\MM$, $(\E_{-K}[x])_{K\ge 1}$ has a unique $\sigma$-weak cluster point $\E_{\TT}[x]\in\TT$ and therefore converges $\sigma$-weakly to $\E_{\TT}[x]$. Linearity, positivity, unitality, $\vp$-preservation, and the $\TT$-bimodule property pass immediately to $\E_{\TT}$ in the $\sigma$-weak limit. For normality, if a net $(x_\iota)\subseteq\MM_+$ increases strongly to $x\in\MM_+$, then $\E_{\TT}[x_\iota]\in\TT_+$ increases strongly to some $u\in\TT_+$ with $u\le\E_{\TT}[x]$, while $\vp(u)=\sup_\iota\vp(\E_{\TT}[x_\iota])=\sup_\iota\vp(x_\iota)=\vp(x)=\vp(\E_{\TT}[x])$; faithfulness of $\vp$ gives $u=\E_{\TT}[x]$.

Applying $P_{\MM_{-K}}(x\Omega_\vp)\to P_{\TT}(x\Omega_\vp)$ to both $x$ and $x^*$ (using $\E_{-K}[x]^*=\E_{-K}[x^*]$ and $\E_{\TT}[x]^*=\E_{\TT}[x^*]$) yields~\eqref{eq:mod-back-conv}. Likewise, $\AAcal_0:=\bigcup_{L\ge 1}\MM_L$ is a unital $*$-subalgebra with $\AAcal_0''=\MM$, so $\AAcal_0\Omega_\vp$ is dense in $\HH_\vp$ by von Neumann's bicommutant theorem; thus $P_{\MM_L}\uparrow I$ strongly, giving~\eqref{eq:mod-mart-conv}.

(c) Given $x\in\MM$ with $\E_{\TT}[x]=0$ and $\delta>0$, choose $L\ge 1$ via~\eqref{eq:mod-mart-conv} so that $y:=\E_L[x]\in\MM_L$ obeys $\max\{\|x-y\|_{2,\vp},\|(x-y)^*\|_{2,\vp}\}<\delta/2$. Then $\|y\|_\infty\le\|x\|_\infty$ and $\E_{\TT}[y]=\E_{\TT}[\E_L[x]]=\E_{\TT}[x]=0$. Choose $K\ge 1$ via~\eqref{eq:mod-back-conv} so that $\max\{\|\E_{-K}[y]\|_{2,\vp},\|\E_{-K}[y]^*\|_{2,\vp}\}<\delta/2$, and set $\tilde{x}:=y-\E_{-K}[y]\in\MM_L$. Then $\E_{-K}[\tilde{x}]=0$, $\|\tilde{x}\|_\infty\le 2\|x\|_\infty$, and $\max\{\|x-\tilde{x}\|_{2,\vp},\|(x-\tilde{x})^*\|_{2,\vp}\}<\delta$.
\end{proof}

Next we record the exact KMS modular-strip right-multiplier bound (which explains precisely why right-multiplier $L^2(\MM,\vp)$-bounds fail without a trace, as realized sharply in Theorem~\ref{thm:models-sharp}(c)(ii)). Recall that $y\in\MM_{\an}(\sigma^\vp)$ means $t\mapsto\sigma_t^\vp(y)$ extends to a norm-entire $\MM$-valued function $z\mapsto\sigma_z^\vp(y)$ on $\C$.

\begin{proposition}[Exact KMS modular-strip right-multiplier bound]\label{prop:kms-strip}
Let $(\MM,\vp)$ be a von Neumann algebra with faithful normal state $\vp$. For every $b\in\MM$ and every $y\in\MM_{\an}(\sigma^\vp)$,
\begin{equation}\label{eq:kms-strip}
 \|b\,y\|_{2,\vp} \le \|\sigma_{i/2}^\vp(y)\|_\infty\,\|b\|_{2,\vp}.
\end{equation}
\end{proposition}

\begin{proof}
Let $J_\vp$ and $\Delta_\vp$ be the modular conjugation and modular operator of $(\MM,\vp)$ on $\HH_\vp$, so that $J_\vp\Delta_\vp^{1/2}(a\Omega_\vp)=a^*\Omega_\vp$ for all $a\in\MM$, $\Delta_\vp^{1/2}\Omega_\vp=\Omega_\vp$, and $J_\vp\MM J_\vp=\MM'$. For $y\in\MM_{\an}(\sigma^\vp)$, we have $\sigma_{-i/2}^\vp(y^*)=\Delta_\vp^{1/2}y^*\Delta_\vp^{-1/2}$ on $\operatorname{Dom}(\Delta_\vp^{-1/2})$ and $\sigma_{-i/2}^\vp(y^*)=\sigma_{i/2}^\vp(y)^*$ by analytic continuation of $\sigma_t^\vp(y^*)=\sigma_t^\vp(y)^*$ ($t\in\R$). Thus
\[
 y\Omega_\vp = J_\vp\Delta_\vp^{1/2}(y^*\Omega_\vp) = J_\vp\,\sigma_{-i/2}^\vp(y^*)\Omega_\vp = \big(J_\vp\,\sigma_{-i/2}^\vp(y^*)\,J_\vp\big)\Omega_\vp.
\]
Setting $R_y:=J_\vp\,\sigma_{-i/2}^\vp(y^*)\,J_\vp\in\MM'$, we have $b R_y=R_y b$ and $\|R_y\|_\infty=\|\sigma_{i/2}^\vp(y)\|_\infty$, whence
\[
 \|b\,y\|_{2,\vp} = \|b\,R_y\Omega_\vp\|_{\HH_\vp} = \|R_y(b\Omega_\vp)\|_{\HH_\vp} \le \|\sigma_{i/2}^\vp(y)\|_\infty\,\|b\|_{2,\vp}. \qedhere
\]
\end{proof}

We now prove Theorem~\ref{thm:vigier}, our trace-free replacement for Kaplansky projection subadditivity.

\begin{proof}[Proof of Theorem~\ref{thm:vigier}]
First we verify the elementary operator monotonicity of $A\mapsto(\1+A)^{-1}$ on $\MM_+$: if $0\le A\le B$ in $\MM$, set $R_A:=(\1+A)^{1/2}$ and $R_B:=(\1+B)^{1/2}$ (both positive invertible in $\MM$). Then $R_A^2\le R_B^2$, so $R_B^{-1}R_A^2 R_B^{-1}\le\1$ and $\|R_A R_B^{-1}\|_\infty^2=\|R_B^{-1}R_A^2 R_B^{-1}\|_\infty\le 1$. By the $C^*$-identity $\|X^*X\|_\infty=\|XX^*\|_\infty$ for $X:=R_A R_B^{-1}$, we have $\|R_A R_B^{-2}R_A\|_\infty\le 1$, so $R_A R_B^{-2}R_A\le\1$; conjugating by $R_A^{-1}$ yields $(\1+B)^{-1}=R_B^{-2}\le R_A^{-2}=(\1+A)^{-1}$.

Now let $(b_m)_{m\ge 1}\subseteq\MM_+$ satisfy $C:=\sum_{m=1}^\infty\vp(b_m)<\infty$, and fix $\eta>0$. Set $\tilde{b}_m:=\eta^{-1}b_m\in\MM_+$, and for every $K\ge 1$ define
\[
 S_K := \sum_{m=1}^K \tilde{b}_m \in \MM_+,
 \qquad
 T_K := (\1+S_K)^{-1} \in \MM_+.
\]
Because $0\le S_1\le S_2\le\cdots$, operator monotonicity gives $\1\ge T_1\ge T_2\ge\cdots\ge 0$. By Vigier's monotone convergence theorem, $T_K$ converges strongly to an operator $T\in\MM_+$ satisfying $0\le T\le T_K\le\1$ for all $K\ge 1$.

Define the spectral projection $p:=\1_{[1/2,1]}(T)\in\PP(\MM)$. On the spectrum $[0,1]$ of $T$, the scalar bounds $\1_{[0,1/2)}(t)\le 2(1-t)$ and $\1_{[1/2,1]}(t)\le 2t$ yield via Borel functional calculus
\[
 \1-p \le 2(\1-T)
 \qquad\text{and}\qquad
 p \le 2T.
\]
For every $K\ge 1$, $\1-T_K=S_K(\1+S_K)^{-1}\le S_K$ (as $t/(1+t)\le t$ on $[0,\infty)$). Since $T_K\downarrow T$ strongly (hence $\sigma$-weakly) and $\vp$ is normal,
\[
 \vp(\1-p) \le 2\vp(\1-T) = 2\lim_{K\to\infty}\vp(\1-T_K) \le 2\sup_{K\ge 1}\vp(S_K) = \frac{2}{\eta}\,C.
\]
Next, fix any $K\ge 1$ and put $R_K:=(\1+S_K)^{1/2}\in\MM_+$. Since $p\le 2T\le 2T_K=2R_K^{-2}$, conjugating by $R_K$ gives $R_K p R_K\le 2\cdot\1$. Applying the $C^*$-identity to $X:=R_K p$ yields
\[
 \|p(\1+S_K)p\|_\infty = \|p R_K^2 p\|_\infty = \|X^*X\|_\infty = \|XX^*\|_\infty = \|R_K p R_K\|_\infty \le 2.
\]
Because $p(\1+S_K)p$ is a positive element of the corner algebra $p\MM p$ (whose unit is $p$), $\|p(\1+S_K)p\|_\infty\le 2$ implies $p(\1+S_K)p\le 2p$, hence $p S_K p\le p$. For every $m\ge 1$, taking $K=m$ and using $0\le\tilde{b}_m\le S_m$ gives $p\tilde{b}_m p\le p S_m p\le p$, i.e., $p b_m p\le\eta p$.

For the Borel--Cantelli corollary, if $\sum_{m=1}^\infty\lambda_m^{-2}(\vp(a_m^*a_m)+\vp(a_ma_m^*))<\infty$, choose $M_0\ge 1$ so that $C_0:=\sum_{m\ge M_0}\lambda_m^{-2}(\vp(a_m^*a_m)+\vp(a_ma_m^*))<\varepsilon/2$ and apply~\eqref{eq:vigier-concl} with $\eta=1$ to $b_m:=\lambda_m^{-2}(a_m^*a_m+a_ma_m^*)$ ($m\ge M_0$). Then $\vp(\1-p)\le 2C_0<\varepsilon$ and for all $m\ge M_0$, $p a_m^*a_m p\le\lambda_m^2 p$ and $p a_ma_m^* p\le\lambda_m^2 p$, i.e., $\max\{\|a_m p\|_\infty,\|p a_m\|_\infty\}\le\lambda_m$. When weights $w_m\to\infty$ are present with $\sum w_m\lambda_m^{-2}(\vp(a_m^*a_m)+\vp(a_ma_m^*))<\infty$, applying the same bound to $w_m\lambda_m^{-2}(a_m^*a_m+a_ma_m^*)$ gives $\max\{\|a_m p\|_\infty,\|p a_m\|_\infty\}\le w_m^{-1/2}\lambda_m=o(\lambda_m)$.
\end{proof}

\begin{remark}[Corner application of Theorem~\ref{thm:vigier}]\label{rem:vigier-corner}
Notice that Theorem~\ref{thm:vigier} holds verbatim for any normal positive linear functional $\omega$ on a von Neumann algebra $\mathcal{C}$ with unit $p_1$ (without requiring $\omega(p_1)=1$, since $\omega$ scales linearly on both sides of $\omega(p_1-p)\le\frac{2}{\eta}\sum_m\omega(b_m)$). In particular, if $p_1\in\PP(\MM)$ already satisfies $\vp(\1-p_1)<\varepsilon$, applying Theorem~\ref{thm:vigier} inside the corner algebra $\mathcal{C}:=p_1\MM p_1$ with $\omega:=\vp|_{\mathcal{C}}$ produces a subprojection $E\in\PP(p_1\MM p_1)$ (so $E\le p_1$) with $\vp(p_1-E)<\delta$, and hence exact additivity
\[
 \vp(\1-E) = \vp(\1-p_1) + \vp(p_1-E) < \varepsilon + \delta
\]
even in arbitrary Type~$\mathrm{III}$ von Neumann algebras where Kaplansky subadditivity fails.
\end{remark}

\section{Iterated Operator van der Corput and Pure Peeled-Block Concentration}\label{sec:vdc}

In this section we prove Theorem~\ref{thm:vdc-peel} completely from first principles. Everything rests on three elementary trace-free ingredients: pure $C^*$-algebraic operator van der Corput differencing, Takesaki bimodule peeling in $L^2(\MM,\vp)$, and Theorem~\ref{thm:vigier}.

\begin{lemma}[$C^*$-algebraic operator Cauchy--Schwarz and operator van der Corput]\label{lem:op-vdc}
Let $\MM$ be any $C^*$-algebra.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{(Operator Cauchy--Schwarz.)} For any $A_1,\ldots,A_M\in\MM$,
 \begin{equation}\label{eq:op-cs}
  \left(\sum_{j=1}^M A_j\right)^*\left(\sum_{j=1}^M A_j\right) \le M\sum_{j=1}^M A_j^* A_j.
 \end{equation}
 More generally, for any $A_1,\ldots,A_M,B_1,\ldots,B_M\in\MM$ with $\|A_j\|_\infty\le A$ ($1\le j\le M$),
 \begin{equation}\label{eq:edge-cs-right}
  \left(\frac{1}{M}\sum_{j=1}^M A_j B_j\right)^*\left(\frac{1}{M}\sum_{j=1}^M A_j B_j\right)
  \le \frac{A^2}{M}\sum_{j=1}^M B_j^* B_j,
 \end{equation}
 and for $\|B_j\|_\infty\le B$ ($1\le j\le M$),
 \begin{equation}\label{eq:edge-cs-left}
  \left(\frac{1}{M}\sum_{j=1}^M A_j B_j\right)\left(\frac{1}{M}\sum_{j=1}^M A_j B_j\right)^*
  \le \frac{B^2}{M}\sum_{j=1}^M A_j A_j^*.
 \end{equation}
 \item \emph{(Operator van der Corput with step spacing $R$.)} Let $(Z_n)_{n\ge 1}\subseteq\MM$ satisfy $\|Z_n\|_\infty\le B$ for all $n\ge 1$, let $R,H\ge 1$ be integers, and let $N\ge HR$. Then for every projection $e\in\PP(\MM)$,
 \begin{equation}\label{eq:op-vdc}
  \left\|\left(\frac{1}{N}\sum_{n=1}^N Z_n\right)e\right\|_\infty^2
  \le \frac{2B^2}{H} + \frac{4HRB^2}{N}
      + \frac{4}{H}\sum_{s=1}^{H-1}\left\|e\left(\frac{1}{N}\sum_{m=1}^N Z_m^* Z_{m+sR}\right)e\right\|_\infty.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In any $C^*$-algebra, $\sum_{i,j=1}^M (A_i-A_j)^*(A_i-A_j)\ge 0$, which expands directly to
\[
 2M\sum_{j=1}^M A_j^*A_j - 2\left(\sum_{i=1}^M A_i\right)^*\left(\sum_{j=1}^M A_j\right) \ge 0,
\]
proving~\eqref{eq:op-cs}. Substituting $A_jB_j$ into~\eqref{eq:op-cs} and using $B_j^* A_j^* A_j B_j \le \|A_j\|_\infty^2 B_j^*B_j \le A^2 B_j^*B_j$ gives~\eqref{eq:edge-cs-right}; applying~\eqref{eq:edge-cs-right} to $(B_j^*)(A_j^*)$ gives~\eqref{eq:edge-cs-left}.

(b) Define truncated elements $\widetilde{Z}_m:=Z_m$ for $1\le m\le N$ and $\widetilde{Z}_m:=0$ for $m\notin\{1,\ldots,N\}$. For every $m\in\{1,\ldots,N\}$ and every $r\in\{1,\ldots,H\}$, the index $n:=m-rR$ lies in $[1-HR,N]$, so each $\widetilde{Z}_m$ appears exactly once as $\widetilde{Z}_{n+rR}$ as $n$ ranges over $\{1-HR,\ldots,N\}$. Thus we have the exact identity
\[
 \sum_{n=1}^N Z_n = \sum_{n=1-HR}^N \left(\frac{1}{H}\sum_{r=1}^H \widetilde{Z}_{n+rR}\right).
\]
There are $N+HR\le 2N$ terms in the outer sum, so~\eqref{eq:op-cs} gives
\[
 \left|\frac{1}{N}\sum_{n=1}^N Z_n\right|^2
 \le \frac{N+HR}{N^2 H^2}\sum_{r_1,r_2=1}^H \sum_{n=1-HR}^N \widetilde{Z}_{n+r_1 R}^* \widetilde{Z}_{n+r_2 R}.
\]
For the $H$ diagonal pairs $r_1=r_2$, $\sum_{n=1-HR}^N \widetilde{Z}_{n+r_1 R}^*\widetilde{Z}_{n+r_1 R}=\sum_{m=1}^N Z_m^*Z_m\le N B^2\1$, contributing at most $\frac{N+HR}{NH}B^2\1\le\frac{2B^2}{H}\1$. For each $1\le s\le H-1$, there are $H-s$ pairs with $r_2-r_1=s$ (each yielding $\sum_{m=1}^{N-sR}Z_m^*Z_{m+sR}$) and $H-s$ pairs with $r_1-r_2=s$ (yielding the adjoint $\sum_{m=1}^{N-sR}Z_{m+sR}^*Z_m$). Compressing on both sides by $e\in\PP(\MM)$ and taking $\|\cdot\|_\infty$ (using $\|eX^*e\|_\infty=\|eXe\|_\infty$ and $\frac{N+HR}{N^2H^2}\cdot 2(H-s)\le\frac{4}{NH}$) yields
\[
 \left\|\left(\frac{1}{N}\sum_{n=1}^N Z_n\right)e\right\|_\infty^2
 \le \frac{2B^2}{H} + \frac{4}{H}\sum_{s=1}^{H-1}\left\|e\left(\frac{1}{N}\sum_{m=1}^{N-sR} Z_m^* Z_{m+sR}\right)e\right\|_\infty.
\]
Finally, $\big\|\frac{1}{N}\sum_{m=N-sR+1}^N Z_m^* Z_{m+sR}\big\|_\infty\le\frac{sR}{N}B^2\le\frac{HR}{N}B^2$ for every $1\le s\le H-1$, which gives~\eqref{eq:op-vdc}.
\end{proof}

Next we record the trace-free $L^2(\MM,\vp)$ orthogonality lemma for peeled blocks.

\begin{lemma}[Takesaki bimodule $L^2$-orthogonality for peeled blocks]\label{lem:peel-l2}
Let $(\MM,\vp,\al,\MM_0)$ be a modularly compatible filtered $W^*$-system, let $L,K\ge 1$, and let $b:\N\to\Z$ have monotone bounded multiplicity $M_b:=\sup_{m\in\Z}\#\{n\ge 1:b(n)=m\}<\infty$. Suppose $(W_n)_{n\ge 1}\subseteq\MM$ satisfies $\|W_n\|_\infty\le B_0$ for all $n\ge 1$ and there exists $N_1\ge 1$ such that
\[
 W_n \in \MM_{b(n)+L}
 \qquad\text{and}\qquad
 \E_{b(n)-K}[W_n] = 0
 \qquad(\forall\,n\ge N_1).
\]
Then for every bounded scalar sequence $w=(w_n)_{n\ge 1}\in\ell^\infty(\N)$ and every $N\ge 1$,
\begin{equation}\label{eq:peel-l2}
 \max\left\{
  \vp\!\left(\left|\frac{1}{N}\sum_{n=1}^N w_n W_n\right|^2\right),\,
  \vp\!\left(\left|\left(\frac{1}{N}\sum_{n=1}^N w_n W_n\right)^*\right|^2\right)
 \right\}
 \le \frac{2\|w\|_\infty^2 B_0^2}{N}\!\left(\frac{N_1^2}{N} + (2L+2K+1)M_b\right).
\end{equation}
\end{lemma}

\begin{proof}
Write $\sum_{n=1}^N w_n W_n = S_{\mathrm{init}} + S_{\mathrm{main}}$ where $S_{\mathrm{init}}:=\sum_{n=1}^{\min(N,N_1-1)} w_n W_n$ and $S_{\mathrm{main}}:=\sum_{n=N_1}^N w_n W_n$. By~\eqref{eq:op-cs} with $M=2$, $|S_{\mathrm{init}}+S_{\mathrm{main}}|^2\le 2|S_{\mathrm{init}}|^2+2|S_{\mathrm{main}}|^2$. Here $\|S_{\mathrm{init}}\|_\infty\le N_1\|w\|_\infty B_0$, so $\vp(|S_{\mathrm{init}}|^2)/N^2\le N_1^2\|w\|_\infty^2 B_0^2/N^2$. For $S_{\mathrm{main}}$, expand
\[
 \vp\big(S_{\mathrm{main}}^* S_{\mathrm{main}}\big) = \sum_{m_1,m_2=N_1}^N \overline{w_{m_1}}w_{m_2}\,\vp\big(W_{m_1}^* W_{m_2}\big).
\]
Whenever $b(m_2)>b(m_1)+L+K$, we have $W_{m_1}^*\in\MM_{b(m_1)+L}\subseteq\MM_{b(m_2)-K}$, so the $\MM_{b(m_2)-K}$-bimodule property of $\E_{b(m_2)-K}$ and $\vp\circ\E_{b(m_2)-K}=\vp$ yield
\[
 \vp\big(W_{m_1}^* W_{m_2}\big) = \vp\big(\E_{b(m_2)-K}[W_{m_1}^* W_{m_2}]\big)
 = \vp\big(W_{m_1}^*\E_{b(m_2)-K}[W_{m_2}]\big) = 0.
\]
Symmetrically, whenever $b(m_1)>b(m_2)+L+K$, $\vp(W_{m_1}^*W_{m_2})=\overline{\vp(W_{m_2}^*W_{m_1})}=0$. Thus only pairs $(m_1,m_2)$ with $|b(m_1)-b(m_2)|\le L+K$ survive. For each fixed $m_1\in\{N_1,\ldots,N\}$, there are $2(L+K)+1$ integers within $L+K$ of $b(m_1)$, each attained by $b$ at most $M_b$ times, so at most $(2(L+K)+1)M_b$ indices $m_2$ contribute, each bounded in modulus by $\|w\|_\infty^2 B_0^2$. Hence $\vp(|S_{\mathrm{main}}|^2)\le N(2(L+K)+1)M_b\|w\|_\infty^2 B_0^2$.

Finally, $(W_n^*)$ satisfies the exact same hypotheses ($W_n^*\in\MM_{b(n)+L}$ and $\E_{b(n)-K}[W_n^*]=\E_{b(n)-K}[W_n]^*=0$ for $n\ge N_1$), so applying the bound just proved to $(\overline{w_n}W_n^*)$ yields the identical estimate for $\vp(|(\frac{1}{N}\sum_{n=1}^N w_n W_n)^*|^2)$ and completes~\eqref{eq:peel-l2}.
\end{proof}

We now define the noncommutative cube products generated by iterating Lemma~\ref{lem:op-vdc}(b). Given a sequence $(Y_n)_{n\ge 1}\subseteq\MM$ and a tuple $\bh=(h_1,\ldots,h_d)\in\N^d$ ($d\ge 0$), define $Y_n^{(\emptyset)}:=Y_n$ (for $d=0$) and recursively for $d\ge 1$ and $\bh=(h_1,\ldots,h_d)$:
\begin{equation}\label{eq:nc-cube-def}
 Y_n^{(h_1,\ldots,h_d)} := \big(Y_n^{(h_1,\ldots,h_{d-1})}\big)^* \, Y_{n+h_d}^{(h_1,\ldots,h_{d-1})} \in \MM.
\end{equation}
Similarly define the adjoint cubes $\widetilde{Y}_n^{(\emptyset)}:=Y_n^*$ and $\widetilde{Y}_n^{(h_1,\ldots,h_d)}:=(\widetilde{Y}_n^{(h_1,\ldots,h_{d-1})})^*\,\widetilde{Y}_{n+h_d}^{(h_1,\ldots,h_{d-1})}$.

\begin{lemma}[Takesaki bimodule peeling of noncommutative $d$-cubes]\label{lem:cube-peel}
Under the hypotheses of Theorem~\ref{thm:vdc-peel}, choose an integer $R\ge 1$ and $N_2\ge N_1$ such that:
\begin{itemize}[leftmargin=2em]
 \item $a$ is monotone on $[N_2,\infty)$ (either non-decreasing to $+\infty$ or non-increasing to $-\infty$); and
 \item $|a(n+R)-a(n)| > L+K$ for every $n\ge N_2$.
\end{itemize}
(Such $R,N_2$ exist by Definition~\ref{def:admissible-traj}\textup{(a)}: take $R:=(L+K+1)M_a+1$.)
Then for every integer $d\ge 0$ and every tuple $\bh=(h_1,\ldots,h_d)\in(R\N)^d$, setting
\[
 \omega^*(\bh) := \begin{cases} h_1+\cdots+h_d & \text{if } a(n)\to+\infty, \\ 0 & \text{if } a(n)\to-\infty, \end{cases}
 \qquad
 b_{\bh}(n) := a\big(n+\omega^*(\bh)\big),
\]
both $Y_n^{(\bh)}$ and $\widetilde{Y}_n^{(\bh)}$ satisfy $\max\{\|Y_n^{(\bh)}\|_\infty,\|\widetilde{Y}_n^{(\bh)}\|_\infty\}\le B^{2^d}$ and, for every $n\ge N_2$:
\begin{equation}\label{eq:cube-peeled}
 Y_n^{(\bh)},\,\widetilde{Y}_n^{(\bh)} \in \MM_{b_{\bh}(n)+L}
 \qquad\text{and}\qquad
 \E_{b_{\bh}(n)-K}\big[Y_n^{(\bh)}\big] = \E_{b_{\bh}(n)-K}\big[\widetilde{Y}_n^{(\bh)}\big] = 0.
\end{equation}
\end{lemma}

\begin{proof}
We verify the statement for $Y_n^{(\bh)}$ (the proof for $\widetilde{Y}_n^{(\bh)}$ is identical since $Y_n^*$ satisfies the same hypotheses as $Y_n$). Unwinding~\eqref{eq:nc-cube-def} by induction on $d\ge 0$, $Y_n^{(\bh)}$ is a noncommutative product of $2^d$ factors, one for each vertex $\omega\in\{0,1\}^d$, where the factor corresponding to $\omega$ is either $Y_{n+\omega\cdot\bh}$ or $Y_{n+\omega\cdot\bh}^*$. In particular $\|Y_n^{(\bh)}\|_\infty\le B^{2^d}$, and the vertex
\[
 \omega^* := \begin{cases} (1,\ldots,1) & \text{if } a(n)\to+\infty, \\ (0,\ldots,0) & \text{if } a(n)\to-\infty \end{cases}
\]
appears \emph{exactly once} in the product (with $\omega^*\cdot\bh=\omega^*(\bh)$).

Fix $n\ge N_2$. For every vertex $\omega\in\{0,1\}^d$ with $\omega\neq\omega^*$:
\begin{itemize}[leftmargin=2em]
 \item If $a$ is non-decreasing on $[N_2,\infty)$, then $\omega^*=(1,\ldots,1)$ and some coordinate $\omega_j=0$, so $\omega^*\cdot\bh - \omega\cdot\bh \ge h_j \ge R$. Since $n+\omega\cdot\bh\ge N_2$, monotonicity of $a$ gives
 \[
  a(n+\omega^*\cdot\bh) \ge a(n+\omega\cdot\bh+R) > a(n+\omega\cdot\bh) + L + K,
 \]
 whence $a(n+\omega\cdot\bh)+L < b_{\bh}(n)-K$.
 \item If $a$ is non-increasing on $[N_2,\infty)$, then $\omega^*=(0,\ldots,0)$ and some coordinate $\omega_j=1$, so $\omega\cdot\bh \ge h_j \ge R$. Monotonicity of $a$ gives
 \[
  a(n+\omega\cdot\bh) \le a(n+R) < a(n) - (L+K) = b_{\bh}(n) - (L+K),
 \]
 so again $a(n+\omega\cdot\bh)+L < b_{\bh}(n)-K$.
\end{itemize}
In both cases, $Y_n^{(\bh)}$ factors as $Y_n^{(\bh)} = A \cdot Z \cdot C$, where $Z\in\{Y_{n+\omega^*(\bh)},Y_{n+\omega^*(\bh)}^*\}$ lies in $\MM_{b_{\bh}(n)+L}$ with $\E_{b_{\bh}(n)-K}[Z]=0$, while $A$ and $C$ are products of factors $Y_{n+\omega\cdot\bh}^{(*)}$ ($\omega\neq\omega^*$) all belonging to $\MM_{b_{\bh}(n)-K}\subseteq\MM_{b_{\bh}(n)+L}$. Therefore $Y_n^{(\bh)}\in\MM_{b_{\bh}(n)+L}$, and by the $\MM_{b_{\bh}(n)-K}$-bimodule property of $\E_{b_{\bh}(n)-K}$ (\emph{Takesaki bimodule peeling}),
\[
 \E_{b_{\bh}(n)-K}\big[Y_n^{(\bh)}\big] = \E_{b_{\bh}(n)-K}[A Z C] = A\,\E_{b_{\bh}(n)-K}[Z]\,C = 0. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vdc-peel}]
Let $R\ge 1$ and $N_2\ge N_1$ be as in Lemma~\ref{lem:cube-peel}, and fix $\varepsilon>0$.

We construct a single projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ via Theorem~\ref{thm:vigier} by assembling two countable families of positive operators:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
 \item \emph{All-degree cube family for~\textup{(a)}:} For every integer $d\ge 0$, every $\bh\in(R\N)^d$, every integer $t\ge 1$ (setting $\rho_t:=1+2^{-t}$), and every integer $m\ge 1$ (setting $N_{t,m}:=\lfloor\rho_t^m\rfloor$), put
 \[
  A_{t,m}^{(\bh)} := \frac{1}{N_{t,m}}\sum_{n=1}^{N_{t,m}} Y_n^{(\bh)},
  \qquad
  \widetilde{A}_{t,m}^{(\bh)} := \frac{1}{N_{t,m}}\sum_{n=1}^{N_{t,m}} \widetilde{Y}_n^{(\bh)}.
 \]
 By Lemmas~\ref{lem:peel-l2} and~\ref{lem:cube-peel}, there is an explicit constant $K_{d,\bh}<\infty$ (depending only on $d,\bh,B,L,K,M_a,N_2$) such that for all $t,m\ge 1$,
 \[
  \vp\Big(\big|A_{t,m}^{(\bh)}\big|^2 + \big|(A_{t,m}^{(\bh)})^*\big|^2 + \big|\widetilde{A}_{t,m}^{(\bh)}\big|^2 + \big|(\widetilde{A}_{t,m}^{(\bh)})^*\big|^2\Big)
  \le \frac{K_{d,\bh}}{N_{t,m}}.
 \]
 Since $\sum_{m=1}^\infty N_{t,m}^{-1/2}<\infty$ for every $t\ge 1$, we can pick positive scalars $\gamma_{d,\bh,t}>0$ (summable over all triples $(d,\bh,t)$) so that
 \[
  \sum_{d=0}^\infty \sum_{\bh\in(R\N)^d} \sum_{t=1}^\infty \sum_{m=1}^\infty
  \gamma_{d,\bh,t}\,N_{t,m}^{1/2}\,\vp\Big(\big|A_{t,m}^{(\bh)}\big|^2 + \big|(A_{t,m}^{(\bh)})^*\big|^2 + \big|\widetilde{A}_{t,m}^{(\bh)}\big|^2 + \big|(\widetilde{A}_{t,m}^{(\bh)})^*\big|^2\Big)
  < \frac{\varepsilon}{4}.
 \]
 \item \emph{Quantitative $d=1$ family for~\textup{(b)}:} For every integer $j\ge 1$, set $M_j:=j^{12}$ and $H_j:=j^2$ ($=M_j^{1/6}$), and put $A_{M_j}^{(sR)}:=\frac{1}{M_j}\sum_{n=1}^{M_j}Y_n^{(sR)}$ and $\widetilde{A}_{M_j}^{(sR)}:=\frac{1}{M_j}\sum_{n=1}^{M_j}\widetilde{Y}_n^{(sR)}$ for $1\le s<H_j$. By Lemmas~\ref{lem:peel-l2} and~\ref{lem:cube-peel} applied with $d=1$ and $\bh=(sR)$, the constant $K_1:=4B^4\big(N_2^2+(2(L+K)+1)M_a\big)$ is \emph{independent of $s$}, so
 \[
  \vp\Big(\big|A_{M_j}^{(sR)}\big|^2 + \big|\widetilde{A}_{M_j}^{(sR)}\big|^2\Big) \le \frac{K_1}{M_j}
  \qquad(\forall\,1\le s<H_j).
 \]
 Summing over $1\le s<H_j=j^2$ and multiplying by $M_j^{1/2}=j^6$ gives
 \[
  \sum_{j=1}^\infty \sum_{s=1}^{H_j-1} M_j^{1/2}\,\vp\Big(\big|A_{M_j}^{(sR)}\big|^2 + \big|\widetilde{A}_{M_j}^{(sR)}\big|^2\Big)
  \le K_1\sum_{j=1}^\infty j^2\cdot j^6\cdot j^{-12} = K_1\sum_{j=1}^\infty j^{-4} < \infty.
 \]
 Hence we can choose a constant $\beta>0$ so that
 \[
  \beta\sum_{j=1}^\infty \sum_{s=1}^{H_j-1} M_j^{1/2}\,\vp\Big(\big|A_{M_j}^{(sR)}\big|^2 + \big|\widetilde{A}_{M_j}^{(sR)}\big|^2\Big)
  < \frac{\varepsilon}{4}.
 \]
\end{enumerate}
Applying Theorem~\ref{thm:vigier} with $\eta=1$ to the combined countable family of positive operators in (1) and (2) (whose total $\vp$-sum is strictly less than $\varepsilon/2$) yields a \emph{single} projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ satisfying:
\begin{itemize}[leftmargin=2em]
 \item For every $d\ge 0$, every $\bh\in(R\N)^d$, and every $t\ge 1$,
 \begin{equation}\label{eq:e-cube-vanish}
  \lim_{m\to\infty}\max\Big\{\big\|A_{t,m}^{(\bh)}e\big\|_\infty,\;\big\|e A_{t,m}^{(\bh)}\big\|_\infty,\;\big\|\widetilde{A}_{t,m}^{(\bh)}e\big\|_\infty,\;\big\|e\widetilde{A}_{t,m}^{(\bh)}\big\|_\infty\Big\} = 0;
 \end{equation}
 \item For every $j\ge 1$ and every $1\le s<H_j=j^2$,
 \begin{equation}\label{eq:e-quant-bound}
  \max\Big\{\big\|e A_{M_j}^{(sR)} e\big\|_\infty,\;\big\|e \widetilde{A}_{M_j}^{(sR)} e\big\|_\infty\Big\}
  \le \beta^{-1/2}\,M_j^{-1/4} = \beta^{-1/2}\,j^{-3}.
 \end{equation}
\end{itemize}

\smallskip
\noindent\emph{Proof of~\textup{(a)}.} We first upgrade~\eqref{eq:e-cube-vanish} from lacunary scales $N_{t,m}$ to all $N\to\infty$: for any $N\ge N_{t,1}$, choose $m$ with $N_{t,m}\le N<N_{t,m+1}$. Since $\|Y_n^{(\bh)}\|_\infty\le B^{2^d}$,
\begin{align*}
 \left\|\frac{1}{N}\sum_{n=1}^N Y_n^{(\bh)} - A_{t,m}^{(\bh)}\right\|_\infty
 &\le \left(\frac{1}{N_{t,m}}-\frac{1}{N}\right)N_{t,m}B^{2^d} + \frac{N-N_{t,m}}{N}B^{2^d} \\
 &\le 2\frac{N_{t,m+1}-N_{t,m}}{N_{t,m}}B^{2^d} \le 3\cdot 2^{-t}B^{2^d}
\end{align*}
for all sufficiently large $m$. Sending $m\to\infty$ via~\eqref{eq:e-cube-vanish} and then $t\to\infty$ gives, for every $d\ge 0$ and every $\bh\in(R\N)^d$,
\begin{equation}\label{eq:allN-cube-vanish}
 \lim_{N\to\infty}\max\left\{\left\|e\left(\frac{1}{N}\sum_{n=1}^N Y_n^{(\bh)}\right)e\right\|_\infty,\;\left\|e\left(\frac{1}{N}\sum_{n=1}^N \widetilde{Y}_n^{(\bh)}\right)e\right\|_\infty\right\} = 0,
\end{equation}
and for $d=0$ ($\bh=\emptyset$) even the stronger two-sided limit
\[
 \lim_{N\to\infty}\max\left\{\left\|\left(\frac{1}{N}\sum_{n=1}^N Y_n\right)e\right\|_\infty,\;\left\|e\left(\frac{1}{N}\sum_{n=1}^N Y_n\right)\right\|_\infty\right\} = 0.
\]

Now we prove by induction on $d\ge 0$ that for every $r\ge 0$ and every $\bh\in(R\N)^r$,
\begin{equation}\label{eq:ind-claim}
 \lim_{N\to\infty}\sup_{\substack{P\in\R[n]\\ \deg P\le d}}
 \max\left\{
  \left\|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,Y_n^{(\bh)}\right)e\right\|_\infty,\,
  \left\|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,\widetilde{Y}_n^{(\bh)}\right)e\right\|_\infty
 \right\} = 0.
\end{equation}
For $d=0$, $e(P(n))$ is a constant of modulus $1$, so~\eqref{eq:ind-claim} follows immediately from~\eqref{eq:e-cube-vanish} and the same lacunary gap-filling bound (noting that~\eqref{eq:e-cube-vanish} controls $\|A_{t,m}^{(\bh)}e\|_\infty$ and $\|\widetilde{A}_{t,m}^{(\bh)}e\|_\infty$ directly). Suppose~\eqref{eq:ind-claim} holds for degree $d-1$ ($d\ge 1$), and fix $r\ge 0$, $\bh\in(R\N)^r$, and any integer $H\ge 1$. For any real polynomial $P$ of degree $\le d$, apply Lemma~\ref{lem:op-vdc}(b) to $Z_n:=e(P(n))Y_n^{(\bh)}$ (with $\|Z_n\|_\infty\le B_r:=B^{2^r}$) and step spacing $R$: for all $N\ge HR$,
\begin{align*}
 \left\|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,Y_n^{(\bh)}\right)e\right\|_\infty^2
 &\le \frac{2B_r^2}{H} + \frac{4HRB_r^2}{N} \\
 &\quad + \frac{4}{H}\sum_{s=1}^{H-1}\left\|e\left(\frac{1}{N}\sum_{m=1}^N e\big(P(m+sR)-P(m)\big)\,Y_m^{(\bh,sR)}\right)e\right\|_\infty \\
 &\le \frac{2B_r^2}{H} + \frac{4HRB_r^2}{N} \\
 &\quad + \frac{4}{H}\sum_{s=1}^{H-1}\sup_{\deg Q\le d-1}\left\|\left(\frac{1}{N}\sum_{m=1}^N e(Q(m))\,Y_m^{(\bh,sR)}\right)e\right\|_\infty,
\end{align*}
where we used that $Q(m):=P(m+sR)-P(m)$ has degree at most $d-1$ and $\|eXe\|_\infty\le\|Xe\|_\infty$. Taking $\sup_{\deg P\le d}$ on the left, letting $N\to\infty$ via the induction hypothesis applied to each $(\bh,sR)\in(R\N)^{r+1}$ ($1\le s\le H-1$), and then sending $H\to\infty$ proves the $Y_n^{(\bh)}$ half of~\eqref{eq:ind-claim}. The exact same argument for $\widetilde{Y}_n^{(\bh)}$ proves the second half. Taking $r=0$ ($\bh=\emptyset$) and noting that $\|e(\frac{1}{N}\sum_{n=1}^N e(P(n))Y_n)\|_\infty=\|(\frac{1}{N}\sum_{n=1}^N e(-P(n))Y_n^*)e\|_\infty$ proves~\eqref{eq:peeled-poly}.

\smallskip
\noindent\emph{Proof of~\textup{(b)}.} For every integer $j\ge 1$ large enough that $H_j R=j^2 R\le j^{12}=M_j$ (and $H_j=j^2\ge 2$) and every $\theta\in\R$, apply Lemma~\ref{lem:op-vdc}(b) to $Z_n:=e(n\theta)Y_n$ with $N=M_j$ and $H=H_j$:
\begin{align*}
 \left\|\left(\frac{1}{M_j}\sum_{n=1}^{M_j} e(n\theta)\,Y_n\right)e\right\|_\infty^2
 &\le \frac{2B^2}{H_j} + \frac{4H_j R B^2}{M_j}
  + \frac{4}{H_j}\sum_{s=1}^{H_j-1}\left\|e\left(\frac{1}{M_j}\sum_{n=1}^{M_j} e(sR\theta)\,Y_n^{(sR)}\right)e\right\|_\infty \\
 &\le \frac{2B^2}{j^2} + \frac{4R B^2}{j^{10}} + 4\beta^{-1/2} j^{-3},
\end{align*}
using $|e(sR\theta)|=1$ and~\eqref{eq:e-quant-bound}. Taking square roots and covering the finitely many small $j$ with $j^2 R>j^{12}$ by $\|Y_n\|_\infty\le B$ yields a constant $C_0=C_0(B,L,K,a,N_1,\varepsilon)<\infty$ such that for all $j\ge 1$,
\[
 \sup_{\theta\in\R}\max\left\{
  \left\|\left(\frac{1}{M_j}\sum_{n=1}^{M_j} e(n\theta)\,Y_n\right)e\right\|_\infty,\,
  \left\|e\left(\frac{1}{M_j}\sum_{n=1}^{M_j} e(n\theta)\,Y_n\right)\right\|_\infty
 \right\} \le C_0\,j^{-1} = C_0\,M_j^{-1/12}
\]
(applying the identical estimate to $e(-n\theta)Y_n^*$ for the left-multiplied norm). Now for \emph{every} integer $N\ge 1$, choose the unique $j\ge 1$ with $j^{12}\le N<(j+1)^{12}$. Since
\[
 \frac{N-M_j}{M_j} \le \frac{(j+1)^{12}-j^{12}}{j^{12}} \le \frac{2^{12}}{j} \le 2^{13} N^{-1/12},
\]
the triangle inequality gives $\big\|\frac{1}{N}\sum_{n=1}^N e(n\theta)Y_n - \frac{1}{M_j}\sum_{n=1}^{M_j} e(n\theta)Y_n\big\|_\infty \le 2B\frac{N-M_j}{M_j}\le 2^{14}B N^{-1/12}$, hence
\[
 \sup_{\theta\in\R}\max\left\{
  \left\|\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)e\right\|_\infty,\,
  \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)\right\|_\infty
 \right\} \le C\,N^{-1/12}
 \qquad(\forall\,N\ge 1),
\]
which proves~\eqref{eq:peeled-rate}.

\smallskip
\noindent\emph{Proof of~\textup{(c)}.} For a fixed $w\in\ell^\infty(\N)$, Lemma~\ref{lem:peel-l2} gives $\vp(|\frac{1}{N}\sum_{n=1}^N w_n Y_n|^2+|(\frac{1}{N}\sum_{n=1}^N w_n Y_n)^*|^2)\le K_w/N$ for all $N\ge 1$. Applying Theorem~\ref{thm:vigier} along $N_{t,m}=\lfloor(1+2^{-t})^m\rfloor$ ($t,m\ge 1$) with weights $\gamma_t N_{t,m}^{1/2}$ produces $e_w\in\PP(\MM)$ with $\vp(\1-e_w)<\varepsilon$ on which the lacunary averages vanish two-sidedly; operator-norm gap-filling as in~(a) gives two-sided a.u.\ convergence as $N\to\infty$.
\end{proof}

\section{Type~\texorpdfstring{$\mathrm{III}$}{III} Multiple Ergodic Convergence and Uniform Wiener--Wintner}\label{sec:main-proofs}

We now prove Theorem~\ref{thm:type3-uww}, first establishing the non-tracial operator-majorant transfer for linearly admissible trajectories.

\begin{lemma}[Non-tracial operator-majorant maximal inequality for linearly admissible trajectories]\label{lem:lance-traj}
Let $(\MM,\vp)$ be an arbitrary von Neumann algebra with faithful normal state $\vp$, let $\al\in\Aut(\MM,\vp)$, and let $a:\N\to\Z$ be linearly admissible (Definition~\ref{def:admissible-traj}\textup{(b)}) with parameters $(M_a,C,N_0)$. Then there exists a constant $K_a\ge 1$ (depending only on $M_a,C,N_0$) such that for every $x\in\MM_+$, there exists $d\in\MM_+$ satisfying
\begin{equation}\label{eq:lance-traj}
 \frac{1}{N}\sum_{n=1}^N \al^{a(n)}(x) \le d \quad(\forall\,N\ge 1),
 \qquad
 \|d\|_\infty \le K_a\|x\|_\infty,
 \qquad
 \vp(d) \le K_a\,\|x\|_\infty^{1/2}\,\vp(x)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
If $x=0$, take $d=0$. Otherwise, by homogeneity we may replace $x$ by $x/\|x\|_\infty$ and assume $0\le x\le\1$ (so $\vp(x)\le\vp(x)^{1/2}$). Put $d_0:=\sum_{n=1}^{N_0}\al^{a(n)}(x)\in\MM_+$; then $\|d_0\|_\infty\le N_0$ and $\vp(d_0)=N_0\vp(x)\le N_0\vp(x)^{1/2}$.

Set $C_0:=\lceil C\rceil\in\N$. For every $N\ge 1$, splitting the sum into $n\le\min(N,N_0)$ and $N_0<n\le N$ (where $|a(n)|\le C_0 N$ and each integer $m\in[-C_0 N,C_0 N]$ is hit at most $M_a$ times by $a$), positivity of $\al^{a(n)}(x)$ gives
\begin{align*}
 \frac{1}{N}\sum_{n=1}^N \al^{a(n)}(x)
 &\le d_0 + \frac{M_a}{N}\sum_{m=-C_0 N}^{C_0 N}\al^m(x) \\
 &\le d_0 + M_a(C_0+1)\left(\frac{1}{C_0 N+1}\sum_{m=0}^{C_0 N}\al^m(x) + \frac{1}{C_0 N+1}\sum_{m=0}^{C_0 N}\al^{-m}(x)\right).
\end{align*}
Applying Lance's non-tracial maximal ergodic lemma~\cite[Corollary~5.3]{Lance76} separately to the $\vp$-preserving automorphisms $\al$ and $\al^{-1}$ yields positive elements $c_+,c_-\in\MM_+$ such that $\|c_\pm\|_\infty\le 2$, $\vp(c_\pm)\le 4\vp(x)^{1/2}$, and $\frac{1}{m}\sum_{j=0}^{m-1}\al^{\pm j}(x)\le c_\pm$ for all $m\ge 1$. Setting $d:=d_0+M_a(C_0+1)(c_++c_-)\in\MM_+$ yields~\eqref{eq:lance-traj} with $K_a:=N_0+8M_a(\lceil C\rceil+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:type3-uww}]
By filtration separation~\eqref{eq:filt-sep}, relabeling via $\sigma\in S_k$ does not change the product order; instead we telescope according to the \emph{peeling order} $\sigma(k),\sigma(k-1),\ldots,\sigma(1)$ while keeping the noncommutative product order $1,2,\ldots,k$ completely intact. Explicitly, for each $r\in\{0,1,\ldots,k\}$, set $S_r:=\{\sigma(1),\ldots,\sigma(r)\}$ (with $S_0=\emptyset$ and $S_k=\{1,\ldots,k\}$), and for $j\in\{1,\ldots,k\}$ define $x_j^{(r)}:=x_j$ if $j\in S_r$ and $x_j^{(r)}:=\E_{\TT}[x_j]$ if $j\notin S_r$. Then
\begin{equation}\label{eq:telescope}
 g_n = \prod_{j=1}^k \al^{a_j(n)}(x_j) - \prod_{j=1}^k \al^{a_j(n)}(\E_{\TT}[x_j])
 = \sum_{r=1}^k G_n^{(r)},
\end{equation}
where in the $r$-th summand $G_n^{(r)}$, putting $l:=\sigma(r)\in\{1,\ldots,k\}$, the $l$-th factor is $\mathring{x}_l:=x_l-\E_{\TT}[x_l]$ (which satisfies $\E_{\TT}[\mathring{x}_l]=0$), every factor $j\in S_{r-1}=\{\sigma(1),\ldots,\sigma(r-1)\}$ is $x_j$ (and satisfies $a_l(n)-a_j(n)\to+\infty$), and every factor $j\notin S_r=\{\sigma(1),\ldots,\sigma(r)\}$ is $\E_{\TT}[x_j]\in\TT$ (which lies in $\MM_s$ for \emph{every} $s\in\Z$). Notice that in $G_n^{(r)}$, the factor $\al^{a_l(n)}(\mathring{x}_l)$ may sit anywhere inside the product $1,\ldots,k$ (at position $l$).

Fix $\varepsilon>0$ and let $M:=\max(1,\max_{1\le j\le k}\|x_j\|_\infty)$. We handle parts~(a) and~(b) simultaneously, noting where Lemma~\ref{lem:lance-traj} enters only in~(b).

\smallskip
\noindent\emph{Step 1: Approximation stages for each $r\in\{1,\ldots,k\}$ and $m\ge 1$.}
Fix $r\in\{1,\ldots,k\}$ with $l=\sigma(r)$ and an approximation index $m\ge 1$, and put $\delta_m:=2^{-2m}$.
\begin{itemize}[leftmargin=2em]
 \item For every index $j\in S_{r-1}\cup\{l\}$ such that $x_j\in\AAcal_{\unif}$ (in part~(a), this is \emph{every} $j\in S_{r-1}\cup\{l\}$; in part~(b), this includes every interior index $j\in\{2,\ldots,k-1\}$): by Definition~\ref{def:mod-k-filt}(c), choose $L_{r,m},K_{r,m}\ge 1$ and $y_j\in\MM_{L_{r,m}}$ with $\|x_j-y_j\|_\infty<\delta_m/6$ and (when $x_l\in\AAcal_{\unif}$) $\|\E_{-K_{r,m}}[x_l]-\E_{\TT}[x_l]\|_\infty<\delta_m/3$. Rescaling $\hat{y}_j:=\min(1,M/\|y_j\|_\infty)\,y_j\in\MM_{L_{r,m}}$ (with the standard convention $\hat{y}_j:=0$ if $y_j=0$) guarantees $\|\hat{y}_j\|_\infty\le M$ and $\|x_j-\hat{y}_j\|_\infty\le 2\|x_j-y_j\|_\infty<\delta_m/3$ (since $\|x_j\|_\infty\le M$). Set $\tilde{x}_j^{(r,m)}:=\hat{y}_j\in\MM_{L_{r,m}}$ for $j\in S_{r-1}$ (so $\|\tilde{x}_j^{(r,m)}\|_\infty\le M\le 2M$ and $\|x_j-\tilde{x}_j^{(r,m)}\|_\infty<\delta_m$), and for $j=l$ set $\tilde{x}_l^{(r,m)}:=\hat{y}_l-\E_{-K_{r,m}}[\hat{y}_l]\in\MM_{L_{r,m}}$ (so $\E_{-K_{r,m}}[\tilde{x}_l^{(r,m)}]=0$, $\|\tilde{x}_l^{(r,m)}\|_\infty\le 2M$, and $\|\mathring{x}_l-\tilde{x}_l^{(r,m)}\|_\infty\le 2\|x_l-\hat{y}_l\|_\infty+\|\E_{-K_{r,m}}[x_l]-\E_{\TT}[x_l]\|_\infty<\delta_m$).
 \item In part~(b), for any outer index $j\in\{1,k\}\cap(S_{r-1}\cup\{l\})$ that does not lie in $\AAcal_{\unif}$: by Proposition~\ref{prop:mod-filt}(b), choose $L_{r,m},K_{r,m}\ge 1$ (common to all $j$ at stage $(r,m)$) so that $\max\{\|x_j-\E_{L_{r,m}}[x_j]\|_{2,\vp},\|(x_j-\E_{L_{r,m}}[x_j])^*\|_{2,\vp}\}<\delta_m/2$ and $\max\{\|\E_{-K_{r,m}}[x_l]-\E_{\TT}[x_l]\|_{2,\vp},\|(\E_{-K_{r,m}}[x_l]-\E_{\TT}[x_l])^*\|_{2,\vp}\}<\delta_m/2$. Put $\tilde{x}_j^{(r,m)}:=\E_{L_{r,m}}[x_j]\in\MM_{L_{r,m}}$ if $j\in S_{r-1}$ (obeying $\|\tilde{x}_j^{(r,m)}\|_\infty\le M\le 2M$ and two-sided $L^2$-error $<\delta_m$), and $\tilde{x}_l^{(r,m)}:=\E_{L_{r,m}}[x_l]-\E_{-K_{r,m}}[x_l]\in\MM_{L_{r,m}}$ if $j=l$ (obeying $\E_{-K_{r,m}}[\tilde{x}_l^{(r,m)}]=0$ since $\E_{-K_{r,m}}\circ\E_{L_{r,m}}=\E_{-K_{r,m}}$, $\|\tilde{x}_l^{(r,m)}\|_\infty\le 2\|x_l\|_\infty\le 2M$, and $\max\{\|\mathring{x}_l-\tilde{x}_l^{(r,m)}\|_{2,\vp},\|(\mathring{x}_l-\tilde{x}_l^{(r,m)})^*\|_{2,\vp}\}<\delta_m$).
\end{itemize}
For every $j\notin S_r$, keep $\tilde{x}_j^{(r,m)}:=\E_{\TT}[x_j]\in\TT$ unchanged.

Define the approximating product
\[
 Y_n^{(r,m)} := \prod_{j=1}^k \al^{a_j(n)}\big(\tilde{x}_j^{(r,m)}\big).
\]
Let us verify the peeling condition for $Y_n^{(r,m)}$. By~\eqref{eq:filt-sep}, since $a_l(n)-a_j(n)\to+\infty$ for every $j\in S_{r-1}$, there exists $N_1(r,m)\ge 1$ such that
\[
 a_j(n) + L_{r,m} \le a_l(n) - K_{r,m} \qquad(\forall\,n\ge N_1(r,m),\;\forall\,j\in S_{r-1}).
\]
Moreover, for every $j\notin S_r$, $\al^{a_j(n)}(\E_{\TT}[x_j])\in\TT\subseteq\MM_{a_l(n)-K_{r,m}}$. Thus for all $n\ge N_1(r,m)$, every factor $j\neq l$ in $Y_n^{(r,m)}$ belongs to $\MM_{a_l(n)-K_{r,m}}\subseteq\MM_{a_l(n)+L_{r,m}}$, while the $l$-th factor $\al^{a_l(n)}(\tilde{x}_l^{(r,m)})$ lies in $\MM_{a_l(n)+L_{r,m}}$ and satisfies $\E_{a_l(n)-K_{r,m}}[\al^{a_l(n)}(\tilde{x}_l^{(r,m)})]=0$. By Takesaki bimodule peeling ($\E_s[AbC]=A\E_s[b]C=0$),
\[
 Y_n^{(r,m)} \in \MM_{a_l(n)+L_{r,m}}
 \qquad\text{and}\qquad
 \E_{a_l(n)-K_{r,m}}\big[Y_n^{(r,m)}\big] = 0
 \qquad(\forall\,n\ge N_1(r,m)).
\]

\smallskip
\noindent\emph{Step 2: Error decomposition.}
Write $G_n^{(r)}-Y_n^{(r,m)}$ by telescoping the $k$ factors (with $z_j:=x_j$ for $j\in S_{r-1}$, $z_l:=\mathring{x}_l$, and $z_j:=\E_{\TT}[x_j]$ for $j\notin S_r$):
\[
 G_n^{(r)} - Y_n^{(r,m)} = \sum_{j=1}^k E_n^{(r,m,j)},
\]
where $E_n^{(r,m,j)}$ has $\al^{a_j(n)}(z_j-\tilde{x}_j^{(r,m)})$ in slot $j$, bounded factors of norm $\le 2M$ in all other slots, and vanishes identically for $j\notin S_r$.
\begin{itemize}[leftmargin=2em]
 \item In part~(a) (and for all interior slots $2\le j\le k-1$ in part~(b)): $\|z_j-\tilde{x}_j^{(r,m)}\|_\infty<\delta_m$, so $\|E_n^{(r,m,j)}\|_\infty\le (2M)^{k-1}\delta_m$ \emph{in operator norm uniformly in $n$}, requiring no maximal inequality at all.
 \item In part~(b), for the right-edge slot $j=k$: write $u_{k,r,m}:=z_k-\tilde{x}_k^{(r,m)}$ (with $\|u_{k,r,m}\|_\infty\le 4M$ and $\vp(|u_{k,r,m}|^2)<\delta_m^2$). For every $N\ge 1$ and every real polynomial $P$, outer-edge operator Cauchy--Schwarz~\eqref{eq:edge-cs-right} yields
 \[
  \left|\frac{1}{N}\sum_{n=1}^N e(P(n))\,E_n^{(r,m,k)}\right|^2
  \le (2M)^{2(k-1)}\,\frac{1}{N}\sum_{n=1}^N \al^{a_k(n)}\big(|u_{k,r,m}|^2\big).
 \]
 By Lemma~\ref{lem:lance-traj}, there exists $d_{r,m}^{(R)}\in\MM_+$ such that $\frac{1}{N}\sum_{n=1}^N\al^{a_k(n)}(|u_{k,r,m}|^2)\le d_{r,m}^{(R)}$ for all $N\ge 1$ and
 \[
  \vp\big(d_{r,m}^{(R)}\big) \le K_{a_k}\,\big\||u_{k,r,m}|^2\big\|_\infty^{1/2}\,\vp(|u_{k,r,m}|^2)^{1/2}
  \le 4M K_{a_k}\,\delta_m = 4M K_{a_k}\,2^{-2m}.
 \]
 \item In part~(b), for the left-edge slot $j=1$ (when $k\ge 2$; when $k=1$, slot $j=1$ is handled on both sides): write $u_{1,r,m}:=z_1-\tilde{x}_1^{(r,m)}$ (with $\|u_{1,r,m}\|_\infty\le 4M$ and $\vp(|u_{1,r,m}^*|^2)<\delta_m^2$). By left outer-edge operator Cauchy--Schwarz~\eqref{eq:edge-cs-left}, for every $N\ge 1$ and every $P$,
 \[
  \left|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,E_n^{(r,m,1)}\right)^*\right|^2
  \le (2M)^{2(k-1)}\,\frac{1}{N}\sum_{n=1}^N \al^{a_1(n)}\big(|u_{1,r,m}^*|^2\big),
 \]
 and Lemma~\ref{lem:lance-traj} yields $d_{r,m}^{(L)}\in\MM_+$ dominating $\frac{1}{N}\sum_{n=1}^N\al^{a_1(n)}(|u_{1,r,m}^*|^2)$ for all $N\ge 1$ with $\vp(d_{r,m}^{(L)})\le 4M K_{a_1}\,2^{-2m}$. (When $k=1$, we build both $d_{1,m}^{(R)}$ for $|u_{1,1,m}|^2$ and $d_{1,m}^{(L)}$ for $|u_{1,1,m}^*|^2$.)
\end{itemize}

\smallskip
\noindent\emph{Step 3: Single unified Vigier projection $e\in\PP(\MM)$.}
In part~(a), for each pair $(r,m)$ the proof of Theorem~\ref{thm:vdc-peel} constructs a countable family of positive operators $\mathcal{F}_{r,m}\subseteq\MM_+$ whose total $\vp$-sum can be scaled to $<\varepsilon\,2^{-r-m-2}$ so that any projection $e\in\PP(\MM)$ satisfying $e b e\le e$ for all $b\in\mathcal{F}_{r,m}$ enjoys~\eqref{eq:peeled-poly} and~\eqref{eq:peeled-rate} (on all $N\ge 1$) for $Y_n^{(r,m)}$. Putting all families $\bigcup_{r=1}^k\bigcup_{m=1}^\infty\mathcal{F}_{r,m}$ into a single application of Theorem~\ref{thm:vigier} with $\eta=1$ (total $\vp$-sum $<\varepsilon/2$) produces one projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ on which every $Y_n^{(r,m)}$ satisfies~\eqref{eq:peeled-poly}. Since $\|G_n^{(r)}-Y_n^{(r,m)}\|_\infty\le k(2M)^{k-1}2^{-2m}$ uniformly in $n$, letting $N\to\infty$ and then $m\to\infty$ gives~\eqref{eq:uww-twosided}.

In part~(b), we combine $\bigcup_{r,m}\mathcal{F}_{r,m}$ (scaled to total $\vp$-sum $<\varepsilon/4$) together with the rescaled maximal majorants
\[
 \tilde{d}_{r,m} := 2^{m}\,\gamma_0\big(d_{r,m}^{(R)} + d_{r,m}^{(L)}\big) \in \MM_+
 \qquad(1\le r\le k,\; m\ge 1),
\]
where $\gamma_0>0$ is chosen small enough that $\sum_{r=1}^k\sum_{m=1}^\infty\vp(\tilde{d}_{r,m})\le\gamma_0 k(4M)(K_{a_1}+K_{a_k})\sum_{m=1}^\infty 2^{-m}<\varepsilon/4$. A single call to Theorem~\ref{thm:vigier} with $\eta=1$ (total $\vp$-sum $<\varepsilon/2$) yields one projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item Every peeled block $Y_n^{(r,m)}$ satisfies~\eqref{eq:peeled-poly} and~\eqref{eq:peeled-rate} (for all $N\ge 1$) on $e$;
 \item For every $1\le r\le k$ and $m\ge 1$, $e d_{r,m}^{(R)} e\le \gamma_0^{-1}2^{-m}e$ and $e d_{r,m}^{(L)} e\le\gamma_0^{-1}2^{-m}e$.
\end{enumerate}
Hence for every $N\ge 1$ and every real polynomial $P$ of degree $\le d$:
\begin{align*}
 \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,E_n^{(r,m,k)}\right)e\right\|_\infty
 &\le \left\|\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,E_n^{(r,m,k)}\right)e\right\|_\infty \\
 &\le (2M)^{k-1}\|e d_{r,m}^{(R)} e\|_\infty^{1/2} \le (2M)^{k-1}\gamma_0^{-1/2}2^{-m/2}, \\
 \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,E_n^{(r,m,1)}\right)e\right\|_\infty
 &\le \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(P(n))\,E_n^{(r,m,1)}\right)\right\|_\infty \\
 &\le (2M)^{k-1}\|e d_{r,m}^{(L)} e\|_\infty^{1/2} \le (2M)^{k-1}\gamma_0^{-1/2}2^{-m/2},
\end{align*}
while every interior slot $2\le j\le k-1$ has norm $\le(2M)^{k-1}2^{-2m}$. Summing over $r=1,\ldots,k$, letting $N\to\infty$ via~(i), and then sending $m\to\infty$ proves~\eqref{eq:uww-bau}. When $k=1$, both right and left inequalities apply to the single error term $E_n^{(1,m,1)}$, upgrading~\eqref{eq:uww-bau} to the two-sided a.u.\ limit~\eqref{eq:uww-twosided}.
\end{proof}

\section{Type~\texorpdfstring{$\mathrm{III}$}{III} Parseval--Vigier BFKO Criterion and Universal Return Times}\label{sec:return}

We now prove Theorem~\ref{thm:type3-return}. The crucial observation is that the power-saving $O(N^{-1/12})$ linear-frequency rate from Theorem~\ref{thm:vdc-peel}\textup{(b)} lets us control \emph{arbitrary} (possibly Type~$\mathrm{III}$) target systems $(\NN,\psi,\beta)$ via finite-rank Parseval positive operators and Theorem~\ref{thm:vigier} with \emph{zero} maximal inequality needed on $\NN$.

\begin{lemma}[Type~$\mathrm{III}$ Parseval--Vigier BFKO criterion]\label{lem:bfko-type3}
Let $(\MM,\vp)$ be a von Neumann algebra with faithful normal state $\vp$, let $e\in\PP(\MM)$, and let $(Y_n)_{n\ge 1}\subseteq\MM$ satisfy $\|Y_n\|_\infty\le B$ for all $n\ge 1$ and
\begin{equation}\label{eq:bfko-rate}
 \sup_{\theta\in\R}\max\left\{
  \left\|\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)e\right\|_\infty,\,
  \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)\right\|_\infty
 \right\} \le C_0\,N^{-\gamma}
 \qquad(\forall\,N\ge 1)
\end{equation}
for some constants $C_0<\infty$ and $\gamma>0$. Then for every arbitrary (possibly Type~$\mathrm{III}$) $W^*$-dynamical system $(\NN,\psi,\beta)$ and every $y\in\NN$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Tensor-product $L^2$-decay:} Putting $S_N:=\frac{1}{N}\sum_{n=1}^N Y_n\otimes\beta^n(y)\in\MM\ot\NN$ and $p_1:=e\otimes\1_{\NN}\in\PP(\MM\ot\NN)$, one has for every $N\ge 1$,
 \begin{equation}\label{eq:bfko-tensor}
  (\vp\otimes\psi)\big(p_1 S_N^* S_N p_1\big) \le C_0^2 N^{-2\gamma}\,\psi(y^*y),
  \qquad
  (\vp\otimes\psi)\big(p_1 S_N S_N^* p_1\big) \le C_0^2 N^{-2\gamma}\,\psi(yy^*).
 \end{equation}
 \item \emph{Vector-state Parseval positive operator in $\NN$:} For every unit vector $\xi\in e\HH_\vp$ and every $N\ge 1$, there exist positive operators $W_N,W_N'\in\NN_+$ such that for \emph{every} unit vector $\eta\in e\HH_\vp$,
 \begin{equation}\label{eq:bfko-parseval-dom}
  \left|\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta\rangle\,\beta^n(y)\right|^2 \le W_N,
  \qquad
  \left|\left(\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta\rangle\,\beta^n(y)\right)^*\right|^2 \le W_N',
 \end{equation}
 and
 \begin{equation}\label{eq:bfko-parseval-psi}
  \psi(W_N) \le C_0^2 N^{-2\gamma}\,\psi(y^*y),
  \qquad
  \psi(W_N') \le C_0^2 N^{-2\gamma}\,\psi(yy^*).
 \end{equation}
 \item \emph{Classical Hilbert-space cocycle $L^2$-decay:} For every unit vector $\xi\in e\HH_\vp$, every invertible probability-preserving system $(Y,\mathcal{C},\nu,S)$, every complex Hilbert space $\HH$, every strongly measurable unitary cocycle $\gamma:\Z\times Y\to\Un(\HH)$ (with $\gamma(m+n,y)=\gamma(m,S^n y)\gamma(n,y)$), and every $h\in L^2(Y,\mathcal{C},\nu;\HH)$,
 \begin{equation}\label{eq:bfko-cocycle}
  \int_Y \sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}
  \left\|\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta\rangle\,\gamma(n,y)^{-1}h(S^n y)\right\|_{\HH}^2 d\nu(y)
  \le C_0^2 N^{-2\gamma}\,\|h\|_{L^2(Y;\HH)}^2.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $U_\beta$ be the GNS unitary implementing $\beta$ on $\HH_\psi=L^2(\NN,\psi)$, and let $\mu_y$ (resp.\ $\mu_{y^*}$) be the spectral measure of $y\Omega_\psi$ (resp.\ $y^*\Omega_\psi$) with respect to $U_\beta$ on $\T=\R/\Z$, so that $\langle U_\beta^n(y\Omega_\psi),U_\beta^m(y\Omega_\psi)\rangle=\int_{\T} e((n-m)\theta)\,d\mu_y(\theta)$ and $\mu_y(\T)=\psi(y^*y)$ (resp.\ $\mu_{y^*}(\T)=\psi(yy^*)$).

(a) Expanding $(\vp\otimes\psi)(p_1 S_N^* S_N p_1)=\|S_N p_1(\Omega_\vp\otimes\Omega_\psi)\|_{\HH_\vp\otimes\HH_\psi}^2$ via $\mu_y$ gives
\begin{align*}
 (\vp\otimes\psi)(p_1 S_N^* S_N p_1)
 &= \frac{1}{N^2}\sum_{m,n=1}^N \langle Y_n e\Omega_\vp, Y_m e\Omega_\vp\rangle_{\HH_\vp}\,\langle U_\beta^n(y\Omega_\psi),U_\beta^m(y\Omega_\psi)\rangle_{\HH_\psi} \\
 &= \int_{\T} \left\|\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)e\Omega_\vp\right\|_{\HH_\vp}^2 d\mu_y(\theta)
 \le C_0^2 N^{-2\gamma}\,\psi(y^*y),
\end{align*}
since $\|e\Omega_\vp\|_{\HH_\vp}\le 1$. Applying the same expansion to $S_N^*=\frac{1}{N}\sum_{n=1}^N Y_n^*\otimes\beta^n(y^*)$ (using $\|(e(\frac{1}{N}\sum_{n=1}^N e(-n\theta)Y_n))^*\|_\infty=\|e(\frac{1}{N}\sum_{n=1}^N e(-n\theta)Y_n)\|_\infty\le C_0 N^{-\gamma}$) yields the second bound in~\eqref{eq:bfko-tensor}.

(b) Fix a unit vector $\xi\in e\HH_\vp$ and $N\ge 1$. Let $V_N:=\operatorname{span}\{eY_1\xi,\ldots,eY_N\xi\}\subseteq e\HH_\vp$, a finite-dimensional subspace of dimension $r\le N$, and choose an orthonormal basis $\{\eta_1,\ldots,\eta_r\}$ of $V_N$. Define the finite sums of positive operators in $\NN_+$:
\[
 W_N := \sum_{i=1}^r \left|\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta_i\rangle\,\beta^n(y)\right|^2,
 \qquad
 W_N' := \sum_{i=1}^r \left|\left(\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta_i\rangle\,\beta^n(y)\right)^*\right|^2.
\]
For any unit vector $\eta\in e\HH_\vp$, decompose $\eta=\eta_\parallel+\eta_\perp$ with $\eta_\parallel\in V_N$ ($\|\eta_\parallel\|\le 1$) and $\eta_\perp\perp V_N$; then $\langle Y_n\xi,\eta\rangle=\langle eY_n\xi,\eta_\parallel\rangle=\sum_{i=1}^r c_i\langle Y_n\xi,\eta_i\rangle$ where $c_i:=\langle\eta_i,\eta_\parallel\rangle$ satisfy $\sum_{i=1}^r |c_i|^2=\|\eta_\parallel\|^2\le 1$. For any elements $A_1,\ldots,A_r\in\NN$ and scalars $c_1,\ldots,c_r\in\C$ with $\sum_{i=1}^r |c_i|^2\le 1$, positivity of the $r\times r$ matrix $I_r - (\overline{c_i}c_j)$ implies $(\sum_{i=1}^r c_i A_i)^*(\sum_{j=1}^r c_j A_j)\le\sum_{i=1}^r A_i^*A_i$ (verified directly via vector Cauchy--Schwarz: $\|\sum_{i=1}^r c_i A_i u\|^2\le(\sum_{i=1}^r |c_i|\,\|A_i u\|)^2\le(\sum_{i=1}^r |c_i|^2)\sum_{i=1}^r\|A_i u\|^2$ for every vector $u$ in the Hilbert space). Applying this to $A_i:=\frac{1}{N}\sum_{n=1}^N\langle Y_n\xi,\eta_i\rangle\beta^n(y)$ and to $A_i^*$ proves~\eqref{eq:bfko-parseval-dom}.

Moreover, expanding $\psi(W_N)$ via the spectral measure $\mu_y$ and using Parseval's identity in $V_N$:
\begin{align*}
 \psi(W_N)
 &= \sum_{i=1}^r \int_{\T} \left|\left\langle e\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)\xi,\;\eta_i\right\rangle\right|^2 d\mu_y(\theta) \\
 &= \int_{\T} \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)\xi\right\|_{\HH_\vp}^2 d\mu_y(\theta)
 \le C_0^2 N^{-2\gamma}\,\psi(y^*y).
\end{align*}
Similarly, $\psi(W_N')=\int_{\T}\|e(\frac{1}{N}\sum_{n=1}^N e(-n\theta)Y_n)\xi\|_{\HH_\vp}^2 d\mu_{y^*}(\theta)\le C_0^2 N^{-2\gamma}\psi(yy^*)$, proving~\eqref{eq:bfko-parseval-psi}.

(c) Since $S$ is invertible and $\gamma(m+n,y)=\gamma(m,S^n y)\gamma(n,y)$, the operator $(U_{S,\gamma}h)(y):=\gamma(1,y)^{-1}h(Sy)$ is unitary on $L^2(Y,\mathcal{C},\nu;\HH)$ with $(U_{S,\gamma}^n h)(y)=\gamma(n,y)^{-1}h(S^n y)$ for all $n\in\Z$; let $\mu_h$ be the spectral measure of $h$ for $U_{S,\gamma}$ on $\T$ (with $\mu_h(\T)=\|h\|_{L^2(Y;\HH)}^2$). Using the same finite orthonormal basis $\{\eta_1,\ldots,\eta_r\}$ of $V_N=\operatorname{span}\{eY_1\xi,\ldots,eY_N\xi\}$ (note that because the supremum over unit $\eta\in e\HH_\vp$ depends only on the projection $\eta_\parallel$ onto the finite-dimensional, hence separable, subspace $V_N$, it is $\mathcal{C}$-measurable without any separability hypothesis on $\HH_\vp$ or $\HH$), Cauchy--Schwarz gives for every $y\in Y$,
\[
 \sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}\left\|\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta\rangle\,(U_{S,\gamma}^n h)(y)\right\|_{\HH}^2
 \le \sum_{i=1}^r \left\|\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta_i\rangle\,(U_{S,\gamma}^n h)(y)\right\|_{\HH}^2.
\]
Integrating over $y\in Y$ and applying the spectral theorem for $U_{S,\gamma}$ and Parseval's identity in $V_N$ yields
\begin{align*}
 \int_Y \sum_{i=1}^r \left\|\frac{1}{N}\sum_{n=1}^N \langle Y_n\xi,\eta_i\rangle\,(U_{S,\gamma}^n h)(y)\right\|_{\HH}^2 d\nu(y)
 &= \int_{\T} \left\|e\left(\frac{1}{N}\sum_{n=1}^N e(n\theta)\,Y_n\right)\xi\right\|_{\HH_\vp}^2 d\mu_h(\theta) \\
 &\le C_0^2 N^{-2\gamma}\,\|h\|_{L^2(Y;\HH)}^2. \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:type3-return}]
Let $e\in\PP(\MM)$ with $\vp(\1_{\MM}-e)<\varepsilon$ be the exact projection constructed in the proof of Theorem~\ref{thm:type3-uww}, so that for every stage $m\ge 1$ we have the decomposition $g_n = \sum_{r=1}^k Y_n^{(r,m)} + u_n^{(m)}$, where:
\begin{itemize}[leftmargin=2em]
 \item Each peeled block $Y_n^{(r,m)}$ obeys~\eqref{eq:bfko-rate} with $\gamma=1/12$ and constant $C_{r,m}<\infty$ (by Theorem~\ref{thm:vdc-peel}\textup{(b)});
 \item The remainder decomposes for $k\ge 2$ as $u_n^{(m)}=u_{n,0}^{(m)}+u_{n,R}^{(m)}+u_{n,L}^{(m)}$, where $\|u_{n,0}^{(m)}\|_\infty\le C_1 2^{-2m}$ uniformly in $n$ (in Theorem~\ref{thm:type3-uww}(a), $u_{n,R}^{(m)}=u_{n,L}^{(m)}=0$), while in Theorem~\ref{thm:type3-uww}(b) $u_{n,R}^{(m)}=\sum_{r=1}^k E_n^{(r,m,k)}$ and $u_{n,L}^{(m)}=\sum_{r=1}^k E_n^{(r,m,1)}$ (and when $k=1$, $u_n^{(m)}=E_n^{(1,m,1)}$ is a single remainder term, so setting $u_{n,R}^{(m)}=E_n^{(1,m,1)}$ and $u_{n,0}^{(m)}=u_{n,L}^{(m)}=0$ avoids double-counting while the single term $E_n^{(1,m,1)}$ obeys both one-sided bounds below) satisfy on $e$ for every $N\ge 1$:
 \begin{equation}\label{eq:rem-edge-ctrl}
  \left\|\left(\frac{1}{N}\sum_{n=1}^N A_n u_{n,R}^{(m)}\right)e\right\|_\infty \le C_2 2^{-m/2},
  \qquad
  \left\|e\left(\frac{1}{N}\sum_{n=1}^N u_{n,L}^{(m)} B_n\right)\right\|_\infty \le C_2 2^{-m/2}
 \end{equation}
 for arbitrary contractions $(A_n),(B_n)$, and for every pair of unit vectors $\xi,\eta\in e\HH_\vp$, Cauchy--Schwarz gives $\frac{1}{N}\sum_{n=1}^N|\langle u_{n,R}^{(m)}\xi,\eta\rangle|\le C_2 2^{-m/2}$ and $\frac{1}{N}\sum_{n=1}^N|\langle u_{n,L}^{(m)}\xi,\eta\rangle|\le C_2 2^{-m/2}$: indeed, writing $E_n^{(r,m,k)}=F_n\,\al^{a_k(n)}(u_{k,r,m})$ with $\|F_n\|_\infty\le(2M)^{k-1}$,
 \begin{align*}
  \frac{1}{N}\sum_{n=1}^N \big|\langle F_n\al^{a_k(n)}(u_{k,r,m})\xi,\eta\rangle\big|
  &\le (2M)^{k-1}\left(\frac{1}{N}\sum_{n=1}^N \|\al^{a_k(n)}(u_{k,r,m})\xi\|_{\HH_\vp}^2\right)^{1/2} \\
  &= (2M)^{k-1}\left\langle e\left(\frac{1}{N}\sum_{n=1}^N\al^{a_k(n)}(|u_{k,r,m}|^2)\right)e\xi,\xi\right\rangle^{1/2} \\
  &\le (2M)^{k-1}\gamma_0^{-1/2}2^{-m/2},
 \end{align*}
 and similarly for $E_n^{(r,m,1)}=\al^{a_1(n)}(u_{1,r,m})H_n$ by moving $\al^{a_1(n)}(u_{1,r,m})^*$ onto $\eta\in e\HH_\vp$.
\end{itemize}

\smallskip
\noindent\emph{Proof of~\textup{(a)}.} Fix any $(\NN,\psi,\beta)$, $y\in\NN$, and $\delta>0$. Put $p_1:=e\otimes\1_{\NN}\in\PP(\MM\ot\NN)$ and work inside the corner von Neumann algebra $\mathcal{C}:=p_1(\MM\ot\NN)p_1$ with normal positive functional $\omega:=(\vp\otimes\psi)|_{\mathcal{C}}$ (Remark~\ref{rem:vigier-corner}). For each $1\le r\le k$, $m\ge 1$, $t\ge 1$ ($\rho_t:=1+2^{-t}$), and $j\ge 1$ ($N_{t,j}:=\lfloor\rho_t^j\rfloor$), set $S_{t,j}^{(r,m)}:=\frac{1}{N_{t,j}}\sum_{n=1}^{N_{t,j}} Y_n^{(r,m)}\otimes\beta^n(y)$. By Lemma~\ref{lem:bfko-type3}(a),
\[
 \omega\Big(p_1\big((S_{t,j}^{(r,m)})^* S_{t,j}^{(r,m)} + S_{t,j}^{(r,m)}(S_{t,j}^{(r,m)})^*\big)p_1\Big)
 \le C_{r,m}^2 N_{t,j}^{-1/6}\big(\psi(y^*y)+\psi(yy^*)\big).
\]
Since $\sum_{j=1}^\infty N_{t,j}^{-1/12}<\infty$ for every $t\ge 1$, choosing summable positive weights $\lambda_{r,m,t}>0$ and applying Theorem~\ref{thm:vigier} inside $\mathcal{C}$ to the operators $\lambda_{r,m,t} N_{t,j}^{1/12}\,p_1(|S_{t,j}^{(r,m)}|^2+|(S_{t,j}^{(r,m)})^*|^2)p_1\in\mathcal{C}_+$ yields a projection $E\in\PP(\mathcal{C})$ (so $E\le p_1=e\otimes\1_{\NN}$) with $\omega(p_1-E)<\delta$---hence $(\vp\otimes\psi)(\1_{\MM\ot\NN}-E)<\varepsilon+\delta$---on which every $S_N^{(r,m)}$ converges two-sidedly to $0$ as $N\to\infty$ (via operator-norm lacunary gap-filling along $\rho_t\downarrow 1$).

Finally, for the remainder $u_n^{(m)}\otimes\beta^n(y)$, since $E\le e\otimes\1_{\NN}$, outer-edge Cauchy--Schwarz in $\MM\ot\NN$ gives for every $N\ge 1$:
\begin{align*}
 \left\|E\left(\frac{1}{N}\sum_{n=1}^N u_{n,R}^{(m)}\otimes\beta^n(y)\right)E\right\|_{\MM\ot\NN}
 &\le \left\|\left(\frac{1}{N}\sum_{n=1}^N u_{n,R}^{(m)}\otimes\beta^n(y)\right)(e\otimes\1_{\NN})\right\|_{\MM\ot\NN}
  \le C_2\|y\|_\infty\,2^{-m/2}, \\
 \left\|E\left(\frac{1}{N}\sum_{n=1}^N u_{n,L}^{(m)}\otimes\beta^n(y)\right)E\right\|_{\MM\ot\NN}
 &\le \left\|(e\otimes\1_{\NN})\left(\frac{1}{N}\sum_{n=1}^N u_{n,L}^{(m)}\otimes\beta^n(y)\right)\right\|_{\MM\ot\NN}
  \le C_2\|y\|_\infty\,2^{-m/2},
\end{align*}
while $\big\|\frac{1}{N}\sum_{n=1}^N u_{n,0}^{(m)}\otimes\beta^n(y)\big\|_{\MM\ot\NN}\le C_1\|y\|_\infty 2^{-2m}$. Sending $N\to\infty$ and then $m\to\infty$ proves~(a) (and when $x_1,\ldots,x_k\in\AAcal_{\unif}$ or $k=1$, both sides are controlled without needing two-sided compression by $E$, yielding two-sided a.u.\ convergence).

\smallskip
\noindent\emph{Proof of~\textup{(b)}.} Fix a unit vector $\xi\in e\HH_\vp$, any $(\NN,\psi,\beta)$, $y\in\NN$, and $\delta>0$. For every $1\le r\le k$, $m\ge 1$, $t\ge 1$, and $j\ge 1$ ($N_{t,j}=\lfloor(1+2^{-t})^j\rfloor$), Lemma~\ref{lem:bfko-type3}(b) supplies positive operators $W_{t,j}^{(r,m)},(W_{t,j}^{(r,m)})'\in\NN_+$ dominating $\big|\frac{1}{N_{t,j}}\sum_{n=1}^{N_{t,j}}\langle Y_n^{(r,m)}\xi,\eta\rangle\beta^n(y)\big|^2$ and its adjoint square simultaneously for all unit vectors $\eta\in e\HH_\vp$, with $\psi(W_{t,j}^{(r,m)}+(W_{t,j}^{(r,m)})')\le C_{r,m}^2 N_{t,j}^{-1/6}(\psi(y^*y)+\psi(yy^*))$. Multiplying by $N_{t,j}^{1/12}$ and summable weights $\lambda_{r,m,t}>0$ and applying Theorem~\ref{thm:vigier} in $\NN$ produces a single projection $q\in\PP(\NN)$ with $\psi(\1_{\NN}-q)<\delta$ such that for every $r,m,t$:
\[
 \lim_{j\to\infty}\sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}\max\left\{
  \left\|\left(\frac{1}{N_{t,j}}\sum_{n=1}^{N_{t,j}}\langle Y_n^{(r,m)}\xi,\eta\rangle\beta^n(y)\right)q\right\|_{\NN},\,
  \left\|q\left(\frac{1}{N_{t,j}}\sum_{n=1}^{N_{t,j}}\langle Y_n^{(r,m)}\xi,\eta\rangle\beta^n(y)\right)\right\|_{\NN}
 \right\} = 0.
\]
Operator-norm lacunary gap-filling along $\rho_t=1+2^{-t}\downarrow 1$ extends this to $N\to\infty$ uniformly in $\eta$. Meanwhile, by the scalar remainder estimate established above, for \emph{every} $N\ge 1$ and \emph{every} unit vector $\eta\in e\HH_\vp$,
\[
 \left\|\frac{1}{N}\sum_{n=1}^N \langle u_n^{(m)}\xi,\eta\rangle\,\beta^n(y)\right\|_{\NN}
 \le \|y\|_\infty\cdot\frac{1}{N}\sum_{n=1}^N |\langle u_n^{(m)}\xi,\eta\rangle|
 \le \|y\|_\infty\big(C_1 2^{-2m} + 2C_2 2^{-m/2}\big).
\]
Letting $N\to\infty$ and then $m\to\infty$ proves~(b).

\smallskip
\noindent\emph{Proof of~\textup{(c)}.} First assume $h\in L^\infty(Y,\mathcal{C},\nu;\HH)$ is bounded ($\|h(y)\|_{\HH}\le H_0$ for all $y\in Y$). By Lemma~\ref{lem:bfko-type3}(c) applied to each $Y_n^{(r,m)}$ along $N_{t,j}=\lfloor(1+2^{-t})^j\rfloor$, the $L^2(Y;\R)$-norms of $\sup_{\|\eta\|=1}\big\|\frac{1}{N_{t,j}}\sum_{n=1}^{N_{t,j}}\langle Y_n^{(r,m)}\xi,\eta\rangle\gamma(n,y)^{-1}h(S^n y)\big\|_{\HH}$ are square-summable over $j\ge 1$ ($\sum_j N_{t,j}^{-1/6}<\infty$). By Borel--Cantelli, there is a single $\nu$-conull set $Y_0\subseteq Y$ on which every $(r,m,t)$ vanishes as $j\to\infty$; since $\|h(S^n y)\|_{\HH}\le H_0$, lacunary gap-filling as $t\to\infty$ upgrades this to $N\to\infty$ for every $(r,m)$ on $Y_0$. For the remainder $u_n^{(m)}$, on every $y\in Y$,
\[
 \sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}\left\|\frac{1}{N}\sum_{n=1}^N \langle u_n^{(m)}\xi,\eta\rangle\,\gamma(n,y)^{-1}h(S^n y)\right\|_{\HH}
 \le H_0\big(C_1 2^{-2m} + 2C_2 2^{-m/2}\big).
\]
Sending $N\to\infty$ and then $m\to\infty$ proves~(c) for all $h\in L^\infty(Y;\HH)$.

For general $h\in L^1(Y,\mathcal{C},\nu;\HH)$, choose bounded $h_\ell\in L^\infty(Y;\HH)$ (e.g.\ $h_\ell(y):=h(y)\1_{\{\|h(y)\|_{\HH}\le\ell\}}$) with $\|h-h_\ell\|_{L^1(Y;\HH)}\to 0$. Since $\|g_n\|_\infty\le 2M^k$ for all $n\ge 1$,
\[
 \sup_{\substack{\eta\in e\HH_\vp\\ \|\eta\|=1}}\left\|\frac{1}{N}\sum_{n=1}^N \langle g_n\xi,\eta\rangle\,\gamma(n,y)^{-1}(h-h_\ell)(S^n y)\right\|_{\HH}
 \le 2M^k\cdot\frac{1}{N}\sum_{n=1}^N \big\|(h-h_\ell)(S^n y)\big\|_{\HH}.
\]
By the classical weak-$(1,1)$ maximal ergodic inequality applied to the shifted non-negative function $f(y):=\|(h-h_\ell)(Sy)\|_{\HH}$ (so that $\frac{1}{N}\sum_{n=1}^N\|(h-h_\ell)(S^n y)\|_{\HH}=\frac{1}{N}\sum_{j=0}^{N-1}f(S^j y)$ and $\int_Y f\,d\nu=\|h-h_\ell\|_{L^1(Y;\HH)}$ by $\nu$-invariance of $S$; the 8-line self-contained Garsia proof is recalled here for completeness: for $f\in L^1(Y,\nu)$, $f\ge 0$, and $\lambda>0$, putting $M_N(y):=\max_{0\le n\le N}\sum_{j=0}^{n-1}(f(S^j y)-\lambda)\ge 0$ gives $f-\lambda\ge M_N-M_N\circ S$ on $\{M_N>0\}$ and $M_N=0\le M_N\circ S$ on $\{M_N=0\}$, so $\int_{\{M_N>0\}}(f-\lambda)\,d\nu\ge\int_Y(M_N-M_N\circ S)\,d\nu=0$, hence $\nu(\sup_{n\ge 1}\frac{1}{n}\sum_{j=0}^{n-1}f\circ S^j>\lambda)\le\lambda^{-1}\int f\,d\nu$), a Borel--Cantelli subsequence $h_{\ell_s}$ with $\|h-h_{\ell_s}\|_{L^1}\le 2^{-2s}$ satisfies $\limsup_{N\to\infty}\frac{1}{N}\sum_{n=1}^N\|(h-h_{\ell_s})(S^n y)\|_{\HH}\le 2^{-s}$ for $\nu$-a.e.\ $y\in Y$. Combining this with the bounded case for each $h_{\ell_s}$ (and noting that for each fixed $N$, the supremum over unit $\eta\in e\HH_\vp$ reduces to the finite-dimensional span $\operatorname{span}\{eg_1\xi,\ldots,eg_N\xi\}$ and is therefore $\mathcal{C}$-measurable without separability) proves~(c) for all $h\in L^1(Y;\HH)$.
\end{proof}

\section{Commuting \texorpdfstring{$\Z^k$}{Z\textasciicircum k}-Actions, Indicable Amenable Groups, and \texorpdfstring{$\UT_n(\Z)$}{UT\_n(Z)} Power Averages}\label{sec:groups}

We now prove Theorem~\ref{thm:type3-groups}. Part~(a) reduces immediately to Theorems~\ref{thm:type3-uww}--\ref{thm:type3-return}; parts~(b) and~(c) are completely self-contained, using only Takesaki bimodule $L^2$-orthogonality and Theorem~\ref{thm:vigier}.

\begin{proof}[Proof of Theorem~\ref{thm:type3-groups}]
(a) Since $\gcd(u_1,\ldots,u_k)=1$, $\pi_{\bu}(\bv)=\langle\bv,\bu\rangle$ is surjective onto $\Z$, and as $\MM_0$ is a modularly compatible $\pi_{\bu}$-directed $K$-filtration, each shift $\al_j^n=\al_{n\be_j}$ maps $\MM_r$ onto $\MM_{r+u_j n}$ and satisfies $\al_j^n\circ\E_r\circ\al_j^{-n}=\E_{r+u_j n}$. Because $u_1,\ldots,u_k\in\Z\setminus\{0\}$ are distinct, the projected trajectories $a_j(n):=u_j n$ ($1\le j\le k$) are linearly admissible and filtration-separated. Every step of Sections~\ref{sec:vdc}--\ref{sec:return} (with $\al_j^n$ in place of $\al^{a_j(n)}$ and Lemma~\ref{lem:lance-traj} applied to each individual $\al_j\in\Aut(\MM,\vp)$) applies verbatim, proving~(a).

\smallskip
\noindent\emph{Proof of~\textup{(b)}.} Let $G$ be countable with surjective homomorphism $\pi:G\to\Z$, and let $\al_1,\ldots,\al_k:G\to\Aut(\MM,\vp)$ commute with modularly compatible $\pi_{\bu}$-directed $K$-filtration $\MM_0$ for $\pi_{\bu}(g_1,\ldots,g_k)=\sum_{j=1}^k u_j\pi(g_j)$ (surjective onto $\Z$ since $\gcd(u_1,\ldots,u_k)=1$), where $u_1,\ldots,u_k\in\Z\setminus\{0\}$ are distinct. Set $M:=\max(1,\max_{1\le j\le k}\|x_j\|_\infty)$, $B_0:=(2M)^k$, and $D_g:=\prod_{j=1}^k\al_j^g(x_j)-\prod_{j=1}^k\al_j^g(\E_{\TT}[x_j])$. Relabel $u_{\sigma(1)}<\cdots<u_{\sigma(k)}$.

Fix a stage $m\ge 1$. Since $x_1,\ldots,x_k\in\AAcal_{\unif}$, choose a \emph{single} pair of integers $L_m,K_m\ge 1$ common to all $j\in\{1,\ldots,k\}$ such that there exist $y_j^{(m)}\in\MM_{L_m}$ with $\|x_j-y_j^{(m)}\|_\infty<2^{-m}/6$ and $\|\E_{-K_m}[x_j]-\E_{\TT}[x_j]\|_\infty<2^{-m}/3$. Rescaling $\hat{y}_j^{(m)}:=\min(1,M/\|y_j^{(m)}\|_\infty)\,y_j^{(m)}\in\MM_{L_m}$ (with $\hat{y}_j^{(m)}:=0$ if $y_j^{(m)}=0$, as in Step~1 of Theorem~\ref{thm:type3-uww}) gives $\|\hat{y}_j^{(m)}\|_\infty\le M$, $\|x_j-\hat{y}_j^{(m)}\|_\infty<2^{-m}/3$, and $\tilde{z}_j^{(m)}:=\hat{y}_j^{(m)}-\E_{-K_m}[\hat{y}_j^{(m)}]\in\MM_{L_m}$ with $\E_{-K_m}[\tilde{z}_j^{(m)}]=0$, $\|\tilde{z}_j^{(m)}\|_\infty\le 2M$, and $\|\mathring{x}_j-\tilde{z}_j^{(m)}\|_\infty<2^{-m}$. Put $R_m:=L_m+K_m+1$ and split $F_N$ once at stage $m$ into three disjoint pieces:
\[
 F_N^+ := \{g\in F_N : \pi(g)\ge R_m\},
 \quad
 F_N^- := \{g\in F_N : \pi(g)\le -R_m\},
 \quad
 F_N^0 := \{g\in F_N : |\pi(g)|<R_m\}.
\]
\begin{itemize}[leftmargin=2em]
 \item On the middle slice $F_N^0$, there are $2R_m-1$ slabs of $\pi$, and $\|D_g\|_\infty\le 2M^k$, so directly on $D_g$,
 \[
  \left\|\frac{1}{|F_N|}\sum_{g\in F_N^0} w(g)D_g\right\|_\infty
  \le 2M^k\|w\|_\infty\cdot\frac{|F_N^0|}{|F_N|}
  \le 2M^k(2R_m-1)\|w\|_\infty\,\omega_\pi(F_N) \longrightarrow 0
 \]
 in operator norm as $N\to\infty$ (since $\sum_N\omega_\pi(F_N)<\infty\Rightarrow\omega_\pi(F_N)\to 0$).
 \item On $F_N^+$ ($\pi(g)\ge R_m$), telescope $D_g=\sum_{r=1}^k G_g^{(+,r)}$ in forward order $\sigma(k),\ldots,\sigma(1)$ as in~\eqref{eq:telescope}: in the $r$-th term ($l=\sigma(r)$), replace $x_j$ by $\hat{y}_j^{(m)}$ for $j\in S_{r-1}$ (where $u_j<u_l$), replace $\mathring{x}_l$ by $\tilde{z}_l^{(m)}$, and keep $\E_{\TT}[x_j]\in\TT$ for $j\notin S_r$, forming $Y_g^{(+,r,m)}$ with $\|Y_g^{(+,r,m)}\|_\infty\le B_0$ and $\|G_g^{(+,r)}-Y_g^{(+,r,m)}\|_\infty\le k(2M)^{k-1}2^{-m}$ uniformly in $g$. For every $g\in F_N^+$ and $j\in S_{r-1}$, $u_j\le u_l-1$ gives $u_j\pi(g)+L_m\le u_l\pi(g)-R_m+L_m=u_l\pi(g)-K_m-1<u_l\pi(g)-K_m$, while every $j\notin S_r$ lies in $\TT\subseteq\MM_{u_l\pi(g)-K_m}$. By Takesaki bimodule peeling,
 \[
  Y_g^{(+,r,m)} \in \MM_{u_l\pi(g)+L_m}
  \qquad\text{and}\qquad
  \E_{u_l\pi(g)-K_m}\big[Y_g^{(+,r,m)}\big] = 0
  \qquad(\forall\,g\in F_N^+).
 \]
 Expanding $\vp((S_N^{(+,r,m)})^* S_N^{(+,r,m)})$ for $S_N^{(+,r,m)}:=\frac{1}{|F_N|}\sum_{g\in F_N^+}w(g)Y_g^{(+,r,m)}$, any pair $(g_1,g_2)\in F_N^+\times F_N^+$ with $|u_l\pi(g_1)-u_l\pi(g_2)|>L_m+K_m$ has $\vp((Y_{g_1}^{(+,r,m)})^*Y_{g_2}^{(+,r,m)})=0$ by the bimodule property of $\E_{u_l\pi(g_2)-K_m}$ (or its conjugate). Since $|u_l|\ge 1$, every surviving pair obeys $|\pi(g_1)-\pi(g_2)|\le L_m+K_m$, leaving at most $2(L_m+K_m)+1$ slab indices per $g_1$, each containing at most $\omega_\pi(F_N)|F_N|$ elements $g_2\in F_N$. Thus
 \[
  \max\Big\{\vp\big(|S_N^{(+,r,m)}|^2\big),\;\vp\big(|(S_N^{(+,r,m)})^*|^2\big)\Big\}
  \le \big(2(L_m+K_m)+1\big)\|w\|_\infty^2 B_0^2\,\omega_\pi(F_N).
 \]
 \item On $F_N^-$ ($\pi(g)\le -R_m$), the ordering of $u_j\pi(g)$ reverses: the largest value of $u_j\pi(g)$ is now $u_{\sigma(1)}\pi(g)$. Telescope $D_g=\sum_{r=1}^k G_g^{(-,r)}$ in the \emph{reverse} order $\sigma(1),\sigma(2),\ldots,\sigma(k)$ (in the $r$-th term $l'=\sigma(r)$, every $j$ with $u_j>u_{l'}$ is replaced by $\hat{y}_j^{(m)}$ and obeys $u_j\pi(g)+L_m\le u_{l'}\pi(g)-K_m-1$, while every $j$ with $u_j<u_{l'}$ is $\E_{\TT}[x_j]\in\TT$ and $\mathring{x}_{l'}$ is replaced by $\tilde{z}_{l'}^{(m)}$), giving $Y_g^{(-,r,m)}$ with $\|G_g^{(-,r)}-Y_g^{(-,r,m)}\|_\infty\le k(2M)^{k-1}2^{-m}$ and the identical slab-orthogonality bound for $S_N^{(-,r,m)}:=\frac{1}{|F_N|}\sum_{g\in F_N^-}w(g)Y_g^{(-,r,m)}$:
 \[
  \max\Big\{\vp\big(|S_N^{(-,r,m)}|^2\big),\;\vp\big(|(S_N^{(-,r,m)})^*|^2\big)\Big\}
  \le \big(2(L_m+K_m)+1\big)\|w\|_\infty^2 B_0^2\,\omega_\pi(F_N).
 \]
\end{itemize}
Because $\sum_{N=1}^\infty\omega_\pi(F_N)<\infty$, pick $\lambda_N:=\big(\sum_{j\ge N}\omega_\pi(F_j)\big)^{1/4}\downarrow 0$, which satisfies $W:=\sum_{N=1}^\infty\lambda_N^{-2}\omega_\pi(F_N)\le 2(\sum_{j\ge 1}\omega_\pi(F_j))^{1/2}<\infty$. Given $\varepsilon>0$, choose stage-normalized weights
\[
 c_m := \frac{\varepsilon\,2^{-m-4}}{k\big(2(L_m+K_m)+1\big)\big(\|w\|_\infty^2 B_0^2 W + 1\big)} > 0
 \qquad(m\ge 1),
\]
so that summing $c_m\,\lambda_N^{-2}\big(|S_N^{(\pm,r,m)}|^2+|(S_N^{(\pm,r,m)})^*|^2\big)$ over both signs $\pm$, all $1\le r\le k$, all $m\ge 1$, and all $N\ge 1$ has total $\vp$-sum strictly less than $\varepsilon/2$. Applying Theorem~\ref{thm:vigier} with $\eta=1$ yields a single projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ on which every $S_N^{(\pm,r,m)}$ vanishes two-sidedly as $N\to\infty$ (since $\lambda_N\to 0$); combining with the $F_N^0$ norm bound and sending $m\to\infty$ proves~(b).

\smallskip
\noindent\emph{Proof of~\textup{(c)}.} For $G=\UT_n(\Z)$ with $\pi(I+U)=u_{1,2}\in\Z$ and $F_N=\{I+U:|u_{i,j}|\le N^{j-i}\}$, note first that $\pi(A^{m_j})=m_j\pi(A)$ for all $A\in\UT_n(\Z)$ (since $\pi$ is a group homomorphism). Moreover, $|F_N|=\prod_{1\le i<j\le n}(2N^{j-i}+1)$ satisfies $|F_{N+1}|/|F_N|\to 1$, and for every $r\in\Z$ with $|r|\le N$, the slab $F_N\cap\pi^{-1}(r)$ has size $|F_N|/(2N+1)$, so $\omega_\pi(F_N)=(2N+1)^{-1}$.

Apply the exact same stage-$m$ common $(L_m,K_m)$ cutoff $R_m=L_m+K_m+1$ and two-sided telescoping (forward ordering on $F_N^+=\{A\in F_N:\pi(A)\ge R_m\}$, reverse ordering on $F_N^-=\{A\in F_N:\pi(A)\le -R_m\}$, direct norm bound on $F_N^0$) with $m_1,\ldots,m_k$ in place of $u_1,\ldots,u_k$. For each stage $m\ge 1$ and approximating block $Y_A^{(\pm,r,m)}$, the exact slab-orthogonality calculation of~(b) gives
\[
 \max\Big\{\vp\big(|S_N^{(\pm,r,m)}|^2\big),\;\vp\big(|(S_N^{(\pm,r,m)})^*|^2\big)\Big\}
 \le \frac{\big(2(L_m+K_m)+1\big)\|w\|_\infty^2 B_0^2}{2N+1}
 \qquad(\forall\,N\ge 1).
\]
Choosing stage-and-scale-normalized weights $c_{m,t}>0$ absorbing $(2(L_m+K_m)+1)$ and $\sum_{j=1}^\infty N_{t,j}^{-1/2}<\infty$ along $N_{t,j}=\lfloor(1+2^{-t})^j\rfloor$ ($t,j\ge 1$) so the total $\vp$-sum of $c_{m,t} N_{t,j}^{1/2}(|S_{N_{t,j}}^{(\pm,r,m)}|^2+|(S_{N_{t,j}}^{(\pm,r,m)})^*|^2)$ is $<\varepsilon/2$, Theorem~\ref{thm:vigier} yields a single projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ on which every $S_{N_{t,j}}^{(\pm,r,m)}$ vanishes two-sidedly as $j\to\infty$. Finally, because $F_1\subseteq F_2\subseteq\cdots$ are nested with $|F_{N+1}|/|F_N|\to 1$, for $N_{t,j}\le N<N_{t,j+1}$ the symmetric difference satisfies $|F_N\setminus F_{N_{t,j}}|/|F_N|\le 1 - |F_{N_{t,j}}|/|F_{N_{t,j+1}}|\to 1-(1+2^{-t})^{-D_n}$ where $D_n:=\sum_{1\le i<j\le n}(j-i)=\binom{n+1}{3}$. Sending $j\to\infty$, then $t\to\infty$, and then $m\to\infty$ proves two-sided a.u.\ convergence as $N\to\infty$.
\end{proof}

\section{Concrete Type~\texorpdfstring{$\mathrm{III}$}{III} Models and Sharpness Counterexamples}\label{sec:models}

We conclude by proving Theorem~\ref{thm:models-sharp}, verifying all concrete Type~$\mathrm{III}_\lambda$ and Type~$\mathrm{III}_1$ models and all explicit non-tracial counterexamples with elementary exact calculations.

\begin{proof}[Proof of Theorem~\ref{thm:models-sharp}]
(a) Fix $d\ge 2$ and $\rho_0=\operatorname{diag}(p_1,\ldots,p_d)\in M_d(\C)$ with $p_i>0$, $\sum_{i=1}^d p_i=1$, not all $p_i$ equal, and put $\vp_0(A):=\Tr(\rho_0 A)$. Let $(\MM,\vp):=\overline{\bigotimes}_{n\in\Z}(M_d(\C),\vp_0)$ be the infinite tensor product von Neumann algebra in the GNS representation of the faithful normal product state $\vp=\bigotimes_{n\in\Z}\vp_0$, with right shift $\al\in\Aut(\MM,\vp)$ mapping a local tensor $\bigotimes_{n\in\Z} A_n$ (with $A_n=I_d$ for all but finitely many $n$) to $\bigotimes_{n\in\Z} A_{n-1}$.

Because $\vp=\bigotimes_{n\in\Z}\vp_0$ is a product state, its modular automorphism group acts site-by-site: on local tensors, $\sigma_t^\vp\big(\bigotimes_{n\in\Z} A_n\big)=\bigotimes_{n\in\Z}\rho_0^{it}A_n\rho_0^{-it}$ (verified directly from the KMS condition on each finite tensor product $\bigotimes_{|n|\le L}(M_d(\C),\vp_0)$, where $\vp$ has density $\bigotimes_{|n|\le L}\rho_0$). Consequently, the half-line subalgebra $\MM_r:=\overline{\bigotimes}_{n\le r}M_d(\C)\ot\1_{>r}$ satisfies $\sigma_t^\vp(\MM_r)=\MM_r$ for all $t\in\R$ and admits the normal $\vp$-preserving conditional expectation $\E_r:=\id_{\le r}\otimes\bigotimes_{n>r}\vp_0:\MM\to\MM_r$. Clearly $\MM_r=\al^r(\MM_0)\subseteq\MM_{r+1}$ and $(\bigcup_{r\in\Z}\MM_r)''=\MM$.

To verify $\TT=\bigcap_{r\in\Z}\MM_r=\C\1$ and characterize $\AAcal_{\unif}$, let $\AAcal_{\mathrm{loc}}:=\bigcup_{L\ge 1}\bigotimes_{|n|\le L}M_d(\C)$ be the $*$-algebra of local tensors, whose norm closure is the UHF $C^*$-algebra $\AAcal_{\mathrm{UHF}}:=\overline{\AAcal_{\mathrm{loc}}}^{\|\cdot\|_\infty}$. For any $x\in\bigotimes_{|n|\le L}M_d(\C)$ and every $K>L$, every site in $[-L,L]$ lies strictly above $-K$, so $\E_{-K}[x]=\vp(x)\1$ identically. Hence $\E_{\TT}[x]=\lim_{K\to\infty}\E_{-K}[x]=\vp(x)\1$ for all $x\in\AAcal_{\mathrm{loc}}$. Since $\AAcal_{\mathrm{loc}}$ is $\sigma$-weakly dense in $\MM$ and $\E_{\TT}$ is normal, $\E_{\TT}[x]=\vp(x)\1$ for all $x\in\MM$, proving $\TT=\C\1$. Moreover, every $x\in\AAcal_{\mathrm{loc}}$ lies in $\MM_L$ with $\|\E_{-K}[x]-\E_{\TT}[x]\|_\infty=0$ for $K>L$, so $\AAcal_{\mathrm{UHF}}\subseteq\AAcal_{\unif}$. This inclusion is strict: choosing a nonzero site-$0$ diagonal matrix $z_0$ with $\vp_0(z_0)=0$ and any element $w\in\MM_{-1}\setminus\AAcal_{\mathrm{UHF}}$ (for instance, a measurable indicator in the diagonal subalgebra $L^\infty(\{1,\ldots,d\}^{\Z_{<0}})$ having no a.e.-equal continuous representative), the product $x:=w\otimes z_0\in\MM_0$ satisfies $\E_{-K}[x]=0=\E_{\TT}[x]$ for all $K\ge 1$, hence $x\in\AAcal_{\unif}$; meanwhile, the norm-continuous slice map $\id_{\le -1}\otimes\vp_0(\cdot\,z_0^*)$ preserves $\AAcal_{\mathrm{UHF}}$ and sends $x$ to $\vp_0(z_0z_0^*)w$ with $\vp_0(z_0z_0^*)>0$, proving $x\notin\AAcal_{\mathrm{UHF}}$.

For $d=2$ with $p_1=\frac{1}{1+\lambda}$, $p_2=\frac{\lambda}{1+\lambda}$ ($\lambda\in(0,1)$), $\MM$ is the standard Powers Type~$\mathrm{III}_\lambda$ factor (its modular spectrum is $\{0\}\cup\{\lambda^n:n\in\Z\}$); for $d=3$ with $\log(p_1/p_2)/\log(p_2/p_3)\notin\Q$, the subgroup generated by the eigenvalue ratios $\{p_i/p_j\}$ is dense in $(0,\infty)$, so $\MM$ is an Araki--Woods Type~$\mathrm{III}_1$ factor. Replacing $\Z$ by $\Z^k$ with half-space filtrations $\MM_r:=\overline{\bigotimes}_{\langle\bv,\bu\rangle\le r}(M_d(\C),\vp_0)$ ($\bu\in\Z^k$ with distinct nonzero coordinates and $\gcd(u_1,\ldots,u_k)=1$), by $G^k$ with $\pi_{\bu}$-slab filtrations $\MM_r:=\overline{\bigotimes}_{\pi_{\bu}(\mathbf{g})\le r}(M_d(\C),\vp_0)$ for any indicable group $G$, or by $\UT_n(\Z)$ with $\pi$-slab filtrations $\MM_r:=\overline{\bigotimes}_{\pi(A)\le r}(M_d(\C),\vp_0)$, gives the exact same modularly compatible Type~$\mathrm{III}$ $K$-systems with $\TT=\C\1$ and $\AAcal_{\mathrm{UHF}}\subseteq\AAcal_{\unif}$.

(b) For $(\MM,\vp,\al,\MM_0)$ as in~(a) and any $W^*$-system $(\NN,\psi,\beta)$ with faithful normal $\beta$-invariant state $\psi$, the tensor product $(\MM\ot\NN,\vp\otimes\psi,\al\otimes\beta)$ has faithful normal state $\vp\otimes\psi$ and modular group $\sigma_t^{\vp\otimes\psi}=\sigma_t^\vp\otimes\sigma_t^\psi$, so $\widetilde{\MM}_r:=\MM_r\ot\NN$ is $\sigma_t^{\vp\otimes\psi}$-invariant with normal $(\vp\otimes\psi)$-preserving conditional expectation $\E_r\otimes\id_{\NN}$ and tail $\bigcap_{r\in\Z}(\MM_r\ot\NN)=\C\1_{\MM}\ot\NN=\1_{\MM}\otimes\NN$. Since $\MM$ is Type~$\mathrm{III}_\lambda$, $\MM\ot\NN$ is Type~$\mathrm{III}$ (having no nonzero semifinite central summand), and whenever $\NN$ is semifinite (in particular, abelian or tracial) $\MM\ot\NN$ is purely Type~$\mathrm{III}_\lambda$ (its Connes $T$-set / modular spectrum on every central direct summand is governed by the period $2\pi/|\log\lambda|$ of $\sigma_t^\vp$ modulo inner automorphisms of $\NN$).

(c) Fix $\lambda\in(0,1)$, $p:=\frac{1}{1+\lambda}\in(\frac12,1)$, $q:=\frac{\lambda}{1+\lambda}=1-p\in(0,\frac12)$, and $\rho_\lambda=\operatorname{diag}(p,q)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item For any $\theta\in(0,\pi/2)$, let $v_1:=(\sin\theta,\cos\theta)^T$ and $v_2:=(-\sin\theta,\cos\theta)^T$ be unit vectors in $\C^2$, and set $e:=v_1 v_1^*$ and $f:=v_2 v_2^*$ in $\PP(M_2(\C))$. Because $\det(v_1\; v_2)=2\sin\theta\cos\theta\neq 0$, $v_1$ and $v_2$ span $\C^2$, so $e\vee f=\1$ and $\vp_\lambda(e\vee f)=1$. On the other hand,
 \[
  \vp_\lambda(e) = \vp_\lambda(f) = p\sin^2\theta + q\cos^2\theta = q + (p-q)\sin^2\theta.
 \]
 Choosing $\theta>0$ small enough that $2(p-q)\sin^2\theta<\eta$ yields $\vp_\lambda(e)+\vp_\lambda(f)<2q+\eta=\frac{2\lambda}{1+\lambda}+\eta$.
 \item Put $b:=\begin{pmatrix}0&0\\0&1\end{pmatrix}$ and $y:=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ in $M_2(\C)$. Then $\|y\|_\infty=1$, $\|b\|_{2,\vp_\lambda}^2=\vp_\lambda(b^*b)=q$, and $by=\begin{pmatrix}0&0\\1&0\end{pmatrix}$, so $(by)^*(by)=\begin{pmatrix}1&0\\0&0\end{pmatrix}$ and $\|by\|_{2,\vp_\lambda}^2=p=\lambda^{-1}q=\lambda^{-1}\|b\|_{2,\vp_\lambda}^2$. Meanwhile, $\sigma_t^{\vp_\lambda}(y)=\rho_\lambda^{it}y\rho_\lambda^{-it}=\begin{pmatrix}0&(p/q)^{it}\\(q/p)^{it}&0\end{pmatrix}$, whose analytic continuation to $z=i/2$ is $\sigma_{i/2}^{\vp_\lambda}(y)=\begin{pmatrix}0&(q/p)^{1/2}\\(p/q)^{1/2}&0\end{pmatrix}$ with $\|\sigma_{i/2}^{\vp_\lambda}(y)\|_\infty=(p/q)^{1/2}=\lambda^{-1/2}$, achieving exact equality in~\eqref{eq:kms-strip}.
 \item Put $A:=\begin{pmatrix}-1&0\\0&1\end{pmatrix}$ and $B:=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ in $M_2(\C)^{\sa}$. Since $(A+B)^2=2I$, we have
 \[
  \exp(A+B) = \cosh(\sqrt{2})\,I + \frac{\sinh(\sqrt{2})}{\sqrt{2}}\,(A+B),
 \]
 while $\exp(A)=\operatorname{diag}(e^{-1},e)$ and $\exp(B)=\cosh(1)\,I+\sinh(1)\,B$, so
 \[
  \exp(A)\exp(B) = \begin{pmatrix} e^{-1}\cosh(1) & e^{-1}\sinh(1) \\ e\sinh(1) & e\cosh(1) \end{pmatrix}.
 \]
 In particular, both diagonal entries of $\exp(A)\exp(B)$ are real, so $\vp_\lambda(\exp(A)\exp(B))\in\R$. We compare diagonal entries using elementary series bounds:
 \begin{itemize}
  \item For the $(1,1)$ entry:
  \[
   (\exp(A+B))_{11} = \cosh(\sqrt{2}) - \frac{\sinh(\sqrt{2})}{\sqrt{2}}
   = \sum_{k=1}^\infty \frac{2^k\cdot 2k}{(2k+1)!} > \frac{4}{6} + \frac{16}{120} = \frac{4}{5}.
  \]
  Meanwhile, since $e>1+1+\frac12+\frac16=\frac83$, we have $e^2>\frac{64}{9}>7$, hence $e^{-2}<\frac17$ and
  \[
   (\exp(A)\exp(B))_{11} = \frac{1+e^{-2}}{2} < \frac{1+1/7}{2} = \frac{4}{7}.
  \]
  Thus $(\exp(A+B))_{11}-(\exp(A)\exp(B))_{11}>\frac{4}{5}-\frac{4}{7}=\frac{8}{35}$.
  \item For the $(2,2)$ entry: since $\sum_{k=4}^\infty\frac{1}{k!}<\frac{1}{24}\sum_{j=0}^\infty 4^{-j}=\frac{1}{18}<\frac{1}{12}$, we have $e<2+\frac12+\frac16+\frac{1}{12}=\frac{11}{4}$, so $e^2<\frac{121}{16}<8$ and $(\exp(A)\exp(B))_{22}=\frac{e^2+1}{2}<\frac{9}{2}$. Meanwhile, $(\exp(A+B))_{22}=\cosh(\sqrt{2})+\frac{\sinh(\sqrt{2})}{\sqrt{2}}>(1+1+\frac16)+(1+\frac13)=\frac{7}{2}$. Thus $(\exp(A)\exp(B))_{22}-(\exp(A+B))_{22}<\frac{9}{2}-\frac{7}{2}=1$.
 \end{itemize}
 Combining both entries gives, for every $\lambda\in(0,\frac{8}{35})$,
 \[
  \vp_\lambda\big(\exp(A+B)\big) - \vp_\lambda\big(\exp(A)\exp(B)\big)
  > \frac{1}{1+\lambda}\cdot\frac{8}{35} - \frac{\lambda}{1+\lambda}\cdot 1
  = \frac{8-35\lambda}{35(1+\lambda)} > 0.
 \]
\end{enumerate}

(d) On the Powers Type~$\mathrm{III}_\lambda$ shift $(\MM,\vp,\al)=\overline{\bigotimes}_{n\in\Z}(M_2(\C),\vp_\lambda)$, let $z\in M_2(\C)$ be the site-$0$ diagonal matrix $z:=\operatorname{diag}(1,-p/q)$ (so $\vp_\lambda(z)=0$, and $z$ has eigenvalues $1$ and $-1/\lambda$). For every $N\ge 1$, the tensor product of the $+1$-eigenvector $e_1$ at sites $1,\ldots,N$ (and $2,\ldots,2N$ for bilinear averages) is an eigenvector of $\frac{1}{N}\sum_{n=1}^N\al^n(z)$ and of $\frac{1}{N}\sum_{n=1}^N\al^n(z)\al^{2n}(z)$ with eigenvalue $+1$, so
\[
 \left\|\frac{1}{N}\sum_{n=1}^N \al^n(z)\right\|_\infty \ge 1,
 \qquad
 \left\|\frac{1}{N}\sum_{n=1}^N \al^n(z)\al^{2n}(z)\right\|_\infty \ge 1
 \qquad(\forall\,N\ge 1),
\]
proving failure of operator-norm convergence (and necessity of projection cutoffs $e\in\PP(\MM)$).

Next, taking $c_1=c_2=1$ and $x_1=x_2=z$ gives $\al^n(z)\al^n(z)=\al^n(z^2)$, whose Ces\`aro averages converge a.u.\ to $\vp_\lambda(z^2)\1=(p+p^2/q)\1=\frac{1}{\lambda}\1\neq 0=\vp_\lambda(z)^2\1$, proving necessity of distinct speeds $c_1\neq c_2$.

Finally, form the Type~$\mathrm{III}_\lambda$ tensor product $(\MM\ot\NN,\vp\otimes\psi,\al\otimes\beta)$ of the Powers shift with either: (i) an irrational circle rotation $\NN=L^\infty(\T,m)$, $\beta(f)(t)=f(t+\gamma)$ ($\gamma\notin\Q$), where $x_1=\1\otimes e(t)$, $x_2=\1\otimes e(-t)$ satisfy $\E_{\TT}[x_j]=x_j$, $(\vp\otimes\psi)(x_j)=0$, yet the summand $(\al\otimes\beta)^n(x_1)(\al\otimes\beta)^{2n}(x_2)=\1\otimes e(-n\gamma)$ oscillates at frequency $-\gamma$ (so the uniform Wiener--Wintner supremum equals $1$ at linear phase $\theta=\gamma$, while replacing $x_1$ by $\1\otimes e(2t)$ yields the nonzero unweighted Ces\`aro limit $\1\otimes e(t)\neq 0$); or (ii) the noncommutative quantum torus $\NN=L^\infty(\T^2_\theta,\tau)$ generated by unitaries $U,V$ with $UV=e(\theta)VU$ ($\theta\in\R\setminus\Q$) and automorphism $\beta(U)=e(2\gamma)U$, $\beta(V)=e(-\gamma)V$ ($\gamma\notin\Q$), where $x_1=\1\otimes U$, $x_2=\1\otimes V$ satisfy $(\vp\otimes\psi)(x_j)=0$, yet for the distinct speeds $(c_1,c_2)=(1,2)$ one has $(\al\otimes\beta)^n(x_1)(\al\otimes\beta)^{2n}(x_2)=\1\otimes UV$ while reversing the product order gives $(\al\otimes\beta)^{2n}(x_2)(\al\otimes\beta)^n(x_1)=e(-\theta)\1\otimes UV$, demonstrating both necessity of $\E_{\TT}$ and noncommutative factor-order sensitivity inside Type~$\mathrm{III}_\lambda$ algebras.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}